\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Exact counts on one plane curve with two denominator primes},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Exact counts on one plane curve with two denominator primes}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct one plane curve family over a recursive
localisation of the integers on which the number of points
at each integer input equals the number of distinct outputs
of a prescribed program after polynomial input substitution.
Every witness has one positive integer coordinate and one
positive rational coordinate whose reduced denominator is
a product of two distinct primes.
Maynard's theorem gives two prime positions among 105 forms,
and we encode their possible positions in a single product
congruence.
An estimate for the height of this entire product allows
different local factors to carry the congruence.
Each fibre is a line with two points removed, and the result
persists on the indicated intermediate rings in cyclic fields.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
give existential representations over integers.
Poonen~\cite{Poonen03} proves undecidability over suitable
recursive localisations. Our aim is to control the full
set of witnesses, including their denominators.
For example, the graph \(V=1/(Z(Z+6))\) has
the point \((5,1/55)\). Recovering a computation from such
a pair requires separating the chosen primes from every
other pair that becomes available in the localisation.

Our starting point is the construction in~\cite{Full56}
with two denominator primes. Maynard's
theorem~\cite{May73,MaySmall73} supplies two primes, but
does not specify which two positions they occupy.
Theorem~\ref{th:units90} handles the positions by a list
of plane curves or by a third variable.
In Theorem~\ref{th:single91} all the positions occur on
one smooth plane curve. The price is an increase in the
degree to 5462. We retain the preceding construction and
its arithmetic estimates to make the change explicit.

\begin{figure}[ht]
\centering
\begin{tikzcd}
 105\text{ positions}\arrow[r]&5460\text{ possible pairs}\arrow[d]\\
 \text{one plane curve}&\text{one product congruence}\arrow[l]
\end{tikzcd}
\caption{The position is allowed to vary with the prime.
The estimate is applied before selecting any single factor.}
\label{fig:single91}
\end{figure}
Figure~\ref{fig:single91} indicates why we need an estimate
for the product. It is possible for different factors to
vanish at different primes of the modulus. The proof uses
the full modulus without requiring any individual factor to
vanish everywhere.

\section{A single pairing polynomial for fields of bounded degree}
\label{subsec:cyclopair87}

At a complex embedding the two summands in a power sum can
nearly cancel. We choose the exponent so that the sum has
more cyclotomic factors than there are archimedean places.
One factor then avoids cancellation at every such place.
We use this observation first on each input pair and then
on the difference of the two output powers. The estimates
are elementary and give explicit exponents.

\begin{theorem}\label{th:cyclopair87}
Fix an integer \(n\ge1\). Let \(b\) be odd and positive with
more than \(n\) positive divisors, for instance \(b=3^n\).
Let \(\ell>1\) be odd with all prime factors greater than
\(\max(3,n+1)\). Require
\begin{equation}\label{eq:reserve87}
  \sum_{\substack{j\mid\ell\\j\notin J}}\varphi(j)\ge6b
  \quad\text{whenever }1\in J\subseteq\{j:j\mid\ell\},
                    \quad |J|\le n+1 .
\end{equation}
Take \(A:=2^a>n\) and \(m:=Ab\), with
\[
                 A\ge16\log_2(4b\ell).
\]
For every number field \(K\) of degree at most \(n\), let
\(\mathcal S_K\) consist of the prime ideals \(\mathfrak p\)
not over three for which \(Q:=N\mathfrak p\) satisfies
\begin{equation}\label{eq:psupport87}
        \nu_2(Q-1)\le a,\qquad \gcd(\ell,Q(Q-1))=1.
\end{equation}
The integer polynomial
\[
  F(x,y):=\big((1+3x)^m+(1+3y)^m\big)^\ell+(1+3y)^m
\]
is injective on \(\mathcal O_{K,S}^2\) for every
\(S\subseteq\mathcal S_K\), including infinite subsets.
Here \(\mathcal O_{K,S}\) consists of elements integral
outside \(S\).

The natural density of \(\mathcal S_K\) among prime ideals is
at least
\begin{equation}\label{eq:idealdens87}
                 1-\frac nA-\sum_{q\mid\ell}\frac n{q-1},
\end{equation}
where \(q\) runs over primes. There is also one set of
rational primes, independent of \(K\), of natural density
at least
\begin{equation}\label{eq:ratdens87}
          1-\frac{2n}A-\sum_{q\mid\ell}\frac{n(n+1)}{2(q-1)}
\end{equation}
such that every prime above this set belongs to
\(\mathcal S_K\) in each of the fields. Both lower bounds
can be made arbitrarily close to one.
\end{theorem}

\begin{proof}
Write \(d:=[K:\Q]\), \(V:=S\cup V_\infty\). At a finite
place use the absolute value
\( |t|_{\mathfrak p}:=(N\mathfrak p)^{-\operatorname{ord}_{\mathfrak p}(t)/d}\).
At an infinite place \(w\) take the usual modulus in the
chosen embedding raised to \(\omega_w:=[K_w:\mathbb R]/d\).
Thus \(\sum_{w\mid\infty}\omega_w=1\), and the product
formula gives
\[
          \prod_{w\in V}|t|_w\ge1
                \qquad (0\ne t\in\mathcal O_{K,S}).
\]
In every product below all but finitely many finite factors
equal one, since the elements under consideration are fixed
and nonzero.

Suppose two pairs have the same image. For \(i=1,2\) put
\[
    u_i:=1+3x_i,\qquad v_i:=1+3y_i,\qquad
    W_i:=u_i^m+v_i^m .
\]
All \(u_i,v_i\) are nonzero since they are one modulo three
at every prime over three. A root of \(Z^m=-1\) has order
divisible by \(2^{a+1}\), so its degree is at least
\(2^a>n\). Thus both \(W_i\) are nonzero. Also \(K\)
contains no nontrivial \(\ell\)-th root of unity, since
\(q-1>n\) for every prime \(q\mid\ell\).

If \(W_1^\ell=W_2^\ell\), it follows that \(W_1=W_2\), then
\(v_1^m=v_2^m\) and \(u_1^m=u_2^m\). Both ratios are roots
of unity congruent to one modulo \(3\mathcal O_K\), by
integrality of the roots of unity and the congruences at all
primes over three. For a nontrivial such root \(\xi\), the
absolute norm of \(1-\xi\) would be at least \(3^d\) and at
most \(2^d\). Thus the pairs coincide. This also handles
\(3\mid m\), without any separability assumption modulo three.

Assume henceforth that
\begin{equation}\label{eq:collision87}
            0\ne W_1^\ell-W_2^\ell=v_2^m-v_1^m.
\end{equation}
Write
\[
 \begin{aligned}
   h_{iw}&:=\max(|u_i|_w,|v_i|_w),&
          H_i&:=\prod_{w\in V}h_{iw},\\
   h_w&:=\max(h_{1w},h_{2w}),& H&:=\prod_{w\in V}h_w,\\
   M_w&:=\max(|W_1|_w,|W_2|_w),& M&:=\prod_{w\in V}M_w .
 \end{aligned}
\]
These products are at least one. Moreover \(v_2-v_1\)
is a nonzero element of \(3\mathcal O_{K,S}\). The product
formula and the triangle inequality give
\begin{equation}\label{eq:lowerpair87}
                3\le\prod_{w\in V}|v_2-v_1|_w\le2H .
\end{equation}
For \(h_w=h_{iw}\) we have \(M_w\ge |W_i|_w\). The other
pair, indexed by \(i'\), satisfies
\(|W_{i'}|_w\le c_w h_{i'w}^m\) with \(c_w=1\) at finite
places and \(c_w=2^{\omega_w}\) otherwise. Hence
\[
 \frac{M_w}{h_w^m}
 \ \ge\ \frac{|W_1 W_2|_w}{c_w(h_{1w}h_{2w})^m}.
\]
Taking products gives
\begin{equation}\label{eq:combinepair87}
                   H^m\le 2M(H_1 H_2)^m.
\end{equation}

We next bound \(H_i\) for each \(i\). Write
\(\Phi_j(X,Y):=Y^{\varphi(j)}\Phi_j(X/Y)\) for the
homogeneous cyclotomic polynomial. We have
\[
            W_i=\prod_{j\mid b}\Phi_{2j}(u_i^A,v_i^A).
\]
At each infinite place choose a root of \(Z^b=-1\) nearest
to the quotient of the smaller of \(u_i^A,v_i^A\) in modulus
by the larger, with arbitrary choices in ties. There are
more available orders \(2j\) than places. Fix one order
\(2j\) never chosen for this pair, put \(e:=\varphi(2j)\)
and \(C_i:=\Phi_{2j}(u_i^A,v_i^A)\).
Distinct roots have distance at least
\(2\sin(\pi/b)\ge4/b\), so the quotient is at distance at
least \(2/b\) from every root of order \(2j\). Inversion
preserves the order of a root. Factoring the larger entry
out of each linear form therefore gives
\[
          |C_i|_w\ge b^{-e\omega_w} h_{iw}^{Ae}
                        \qquad(w\mid\infty).
\]

At an odd prime in \(S\), normalise the two entries
\(u_i,v_i\) by dividing by the one of larger absolute value.
Their \(m\)-th powers cannot sum to zero in the residue
field. Indeed a solution would give an element of order
divisible by \(2^{a+1}\), contrary to \eqref{eq:psupport87}.
Every homogeneous factor then has unit value after this
normalisation.
At a dyadic prime let \(e_0:=\operatorname{ord}_{\mathfrak p}2\).
If the normalised sum vanishes in the residue field, the
normalised quotient \(t\) satisfies \(t^b\equiv1\bmod\mathfrak p\)
since the \(A\)-th power is a field automorphism there.
Repeated squaring gives
\[
       \operatorname{ord}_{\mathfrak p}(t^{Ab}-1)
          \ge\min(A,e_0+1)=e_0+1.
\]
Indeed a positive order \(j_0\) of \(z-1\) increases to at
least \(\min(2j_0,j_0+e_0)\) for \(z^2-1\), and
\(A>n\ge e_0\). Thus \(t^{Ab}+1\) has order exactly \(e_0\).
Every normalised factor is integral, so each has order at
most \(e_0\). The dyadic loss over all places is at most
a factor of two. Since \(W_i/C_i\) is a nonzero \(S\)-integer,
we conclude that
\[
 M\ge\prod_{w\in V}|W_i|_w\ge\prod_{w\in V}|C_i|_w
       \ge \frac{H_i^{Ae}}{2b^e},
       \qquad H_i^A\le 2bM .
\]
Combining this with \eqref{eq:combinepair87} gives
\begin{equation}\label{eq:innerpair87}
              H^A\le(2M)^{1/b}(2bM)^2\le8b^2M^3 .
\end{equation}

Finally, at each infinite place choose an \(\ell\)-th
root of unity nearest to the quotient of the smaller of
\(W_1,W_2\) in modulus by the larger. Let \(J\) consist of
the orders chosen, together with one. Set
\[
  R:=\sum_{\substack{j\mid\ell\\j\notin J}}\varphi(j),
  \qquad
  C:=\prod_{\substack{j\mid\ell\\j\notin J}}\Phi_j(W_1,W_2).
\]
The same distance estimate gives
\(|C|_w\ge\ell^{-R\omega_w} M_w^R\) at infinity. At finite
places in \(S\) the absolute value is exactly \(M_w^R\).
Indeed the only possible residue root of \(Z^\ell=1\) is
one, and it is simple by \eqref{eq:psupport87}. Its factor
has already been omitted from \(C\). The complementary
product is a nonzero \(S\)-integer by \eqref{eq:collision87}.
Consequently
\[
        (M/\ell)^R
       \le\prod_{w\in V}|W_1^\ell-W_2^\ell|_w
       \le 2H^m .
\]
Using \eqref{eq:innerpair87} and \(R\ge6b\) gives
\[
        H^{A/2}\le H^{A-3m/R}
           \le 8b^2\ell^3\,2^{3/R}
           \le(4b\ell)^3 .
\]
Thus \(H\le2^{3/8}<3/2\), contradicting
\eqref{eq:lowerpair87}. The proof uses the actual
coordinates, so no finiteness or effectivity assertion
about points of bounded projective height is needed.

For the density assertions we use the Chebotarev density
theorem in its natural density form, for instance
\href{https://aareyanmanzoor.github.io/assets/articles/lagarias-odlyzko.pdf}
{Lagarias and Odlyzko, \emph{Effective Versions of the
Chebotarev Density Theorem}, (1.1)}.
Up to finitely many primes, \(Q\equiv1\bmod t\) means
complete splitting in \(K(\zeta_t)/K\), of degree at least
\(\varphi(t)/n\). Taking \(t=2^{a+1}\) and the distinct
primes dividing \(\ell\) gives \eqref{eq:idealdens87}.
The set has a natural density by applying the same theorem
to the compositum.

For the common rational set omit the primes dividing
\(6\ell\) and all primes \(p\) with
\(p^f\equiv1\bmod t\) for some such \(t\) and \(1\le f\le n\).
Every residue degree is at most \(n\). Modulo a prime \(q\)
dividing \(\ell\), at most \(\sum_{f=1}^n f=n(n+1)/2\)
unit classes are lost. Modulo \(2^{a+1}\) the order is a
power of two and hence divides \(2^{\lfloor\log_2 n\rfloor}\)
if it is at most \(n\). The unit group is the product of a
group of order two and a cyclic group, so at most \(2n\)
classes are lost. Prime densities in arithmetic progressions
give \eqref{eq:ratdens87}.

To realise the hypotheses, choose a prime
\(q>\max(6b+1,n+1)\) and put \(\ell=q^{n+1}\).
At least one positive power of \(q\) is missing from \(J\),
contributing at least \(q-1\) to the sum in
\eqref{eq:reserve87}. The product of \(n+1\) distinct primes
above the same bound also works. All these primes can be
taken arbitrarily large and outside any prescribed finite
set. Then \(a\) can be taken arbitrarily large. This proves
both assertions on approximation to density one.
\end{proof}

For example, take \(n=2\), \(b=9\), \(\ell=59^3=205379\),
and \(A=512\). The three nontrivial divisors of \(\ell\)
have totients at least \(58>54\), and \(4b\ell<2^{23}\).
Thus the same polynomial with \(m=4608\) works in all
quadratic fields. The common rational support has density
at least \(1-4/512-3/58>0.94\).

\section[Height at bounded prime support]{A height bound with a bounded number of prime divisors}
\label{sec:smallrad36}

We need a uniform estimate while the primes in a unit equation
vary. The number of primes can be held fixed during each search.
R.~Zhang~\cite{ZRad36} gives a stronger result without this
restriction. H.~Pasten~\cite[Theorem 1.1]{Pasten36} gives a
quantitative improvement. We include a proof of just the special
case needed here. It uses Zhang's interpolation by finite
differences and Pasten's weighted evaluation set, determinant
and congruence corrections~\cite[Lemmas 2.1, 3.1 and \S5]{Pasten36}.
We keep the interpolation dimension fixed, so a fixed number
of boxes suffices for all the rounding errors. This avoids any
estimate for a product of valuations. A finite trigonometric
polynomial will suffice to choose the interpolation prime.

\begin{lemma}\label{lem:rad36}
Fix \(s\ge1\) and \(\varepsilon>0\). For coprime positive
integers \(a,b\) put \(c=a+b\), \(R=\operatorname{rad}(abc)\)
and \(H=\log c\). If \(\omega(abc)\le s\), then
\[
                         H<R^\varepsilon
\]
for all sufficiently large \(R\), uniformly in the primes.
Consequently \(H\le X^{o(1)}\) uniformly when
\(\omega(abc)\le s\) and all primes of \(abc\) are at most \(X\).
In particular the absolute values of the prime exponents in
rational solutions of \(u+v=1\) supported on any such set of
at most \(s\) primes are bounded by \(X^{o(1)}\).
\end{lemma}

\begin{proof}
Take \(0<\varepsilon\le1\) and fix an integer
\(m>3000/\varepsilon\). We first establish the interpolation
estimate with this fixed \(m\). Multi-indices are nonnegative,
\(|y|=\sum_i y_i\), and \(w^y=\prod_i w_i^{y_i}\), with
\(0\le i<m\).

\paragraph{An evaluation set.}
For a prime \(q\) and integers \(v_i\equiv i\bmod m\),
\(|v_i|\le mq/2\), set
\[
 D=(m+1)q,\qquad K=(m+2)q,\qquad
 V=\{(x,y)\in\Z\times\mathbb N^m:
          |y|\le K,\ 0\le mqx+v\cdot y<K\}.
\]
Write \(\mathcal V\) for \(V\) together with its translate
by one in the \(x\)-direction. Give \(x\) weight \(q\) and
each \(y_i\) weight one. Evaluation on \(V\) is injective on
rational polynomials of weight less than \(D\).

Indeed, suppose such a nonzero polynomial \(P\) vanishes on \(V\).
On the larger set given by \(y\ge0,\ mqx+v\cdot y\ge0\),
its values have bounded denominators and some value is nonzero,
by first varying \(x\) and then the \(y_i\).
Scale \(P\) so these values are integral and at least one
is prime to \(q\). On \(\F_q[u,T_0,\ldots,T_{m-1}]\) define
a linear functional by sending \(u^jT^y\) to zero unless
\(j\equiv v\cdot y\bmod mq\), in which case use
\[
                 P((j-v\cdot y)/(mq),y)\bmod q .
\]
This functional is nonzero. For nonnegative \(a_i\equiv v_i\bmod mq\)
consider the ideal
\[
 I=(u^m-1,\ u^{a_i}T_i-1\ (0\le i<m)).
\]
Multiplication of a monomial by \(u^{mq}-1\) gives a
first difference in \(x\) under the functional. Each factor
\(u^{a_i}T_i-1\) gives a difference shifting \(y_i\) by one
and \(x\) by \((a_i-v_i)/(mq)\). These operations preserve
the support congruence and lower polynomial weight by at
least \(q\) and one, respectively, before reduction.
Since \((u^m-1)^q=u^{mq}-1\), any product of \(K\)
generators has enough such differences to annihilate \(P\),
even after leaving at most \(q-1\) factors of \(u^m-1\)
unpaired with a full block. Thus the functional kills \(I^K\).

With subscripts read cyclically, the same ideal is generated by
\(T_0-1\) and the \(uT_i-T_{i-1}\). Both presentations
impose \(u^m=1\) and \(T_i=u^{m-i}\) and follow from them.
The \(T_i\) therefore span the quotient by \(I\).
Reducing coefficients successively modulo \(I\) shows that
modulo \(I^K\) it suffices to take one \(T_i\) times fewer than
\(K\) of the latter generators. Every monomial so obtained
has \(j<K\) and \(|y|\le K\). Whenever the support congruence
holds it evaluates at a point of \(V\). This would make
the functional zero, proving injectivity.

\paragraph{The determinant estimate.}
Call a rational number a \(Q\)-unit if its numerator and
denominator are prime to the integer \(Q\ge2\). Suppose
\(z,w_i\) are \(Q\)-units with \(z\ne1\) and
\[
 z\equiv1\bmod Q^q,\qquad
 \rho_i w_i\equiv\rho_*\bmod Q ,
\]
where the \(\rho_i,\rho_*\) are positive integer \(Q\)-units
at most \(\exp(t)\), with \(0\le t\le\log Q\).
Let \(h\) be the logarithm of the largest absolute entry
of the primitive integral vector proportional to
\((z^x w^y)_{(x,y)\in\mathcal V}\). We claim that
\begin{equation}\label{eq:radheight36}
              \frac{\log Q-t}{2}
                \le \frac hD+\frac{t}{m+1}+O_m(1).
\end{equation}
Write \(n=x+\lceil K/2\rceil\), so \(0\le n=O(D)\)
on \(\mathcal V\). The primitive entries are
\(b_{x,y}=\gamma z^n w^y\) for a single \(Q\)-unit
\(\gamma\), by primitivity. With columns indexed by \(\mathcal V\) and
multi-index binomials denoting products, take integral rows
\[
 \begin{aligned}
 A_{r,\nu}&=\binom nr\binom y\nu
                 &&(qr+|\nu|<D),\\
 B_\beta&=b_{x,y}\binom y\beta
                 \rho_*^{K-|y|}\rho^{y-\beta}
                 &&(|\beta|<D/2).
 \end{aligned}
\]
In the second row set an entry to zero unless \(y\ge\beta\).
Put \(f_i=\rho_iw_i/\rho_*\). A rational relation would give
\(P(x,y)+z^n f^y G(y)=0\), with \(P\) of weight less than
\(D\) and \(G\) of degree less than \(D/2\). Subtracting
\(z\) times this equation from its translate in \(x\) shows
that \(P(x+1,y)-zP(x,y)\) vanishes on \(V\). It is identically
zero, so comparison of top weights gives \(P=0\), and then
\(G=0\) by injectivity. The binomial bases in the two rows
imply independence.

Take a nonzero square minor using all rows. By the binomial
theorem each \(B_\beta\) is a sum of rows
\[
  \gamma\rho_*^{K-|\beta|}w^\beta
  \binom{\nu}{\beta}(z-1)^r(f-1)^{\nu-\beta} A_{r,\nu}
                 \qquad(r\ge0,\ \nu\ge\beta)
\]
where we extend the formula for \(A_{r,\nu}\) to all weights.
The sum truncates on the finite column set. Subtract the terms
of weight less than \(D\), using coefficients with denominators
prime to \(Q\). The remaining row is divisible by \(Q^{D-|\beta|}\)
in this localisation. Thus the original integral determinant
is divisible by \(Q^{\sum_\beta(D-|\beta|)}\).

There are \(\asymp_m D^m\) rows of the second kind and
\(O_m(D^m)\) of the first, since \(r\le m\) there.
The entries of the first kind are at most \(\exp(O(D))\),
and those of the second at most
\(2^K\exp(h+(K-|\beta|)t)\) in absolute value.
The determinant expansion, with \(N_1\) the number of second
rows, gives
\[
 \sum_\beta (D-|\beta|)(\log Q-t)
       \le N_1(h+qt)+O_m(DN_1).
\]
Here the logarithm of the factorial of the matrix size is
\(O_m(N_1\log D)\). This proves~\eqref{eq:radheight36}.

\paragraph{Congruences from a large triple.}
We allow any upper bound \(W\ge\log R\) to handle small
radicals at the same time. Suppose that along a sequence
with \(W\to\infty\) we have \(H\ge\exp(\varepsilon W)\).
Arrange \(a\le b\), let \(\alpha_k\) run through the at most
\(s\) primes of \(ab\), and write
\[
 z=-a/b=-\alpha^{e},\qquad A=\max_k|e_k|,\qquad
 (H-\log2)/W\le A\le H/\log2 .
\]
The lower bound follows from \(b\ge c/2\).
Set
\[
 d=\lfloor H/(2W)\rfloor,\quad
 Q_0=\prod_{p\mid c}p^{\lfloor v_p(c)/d\rfloor},\quad
 G=\min\{(\log A)/4,(\log Q_0)/2\}.
\]
Then \(Q_0^d\mid c\), and
\(H-dW\le d\log Q_0\le H\), hence \(W\le\log Q_0\le3W\)
for large \(W\). In particular \(G\ge\varepsilon W/8\).

For \(1\le j<\sqrt A\) round the components of \(je/A\)
to form an integral vector \(b(j)\). Partition the error
vectors \(b(j)-je/A\) into \(O_{m,s}(1)\) boxes of side
at most \(1/m\). Group the pairs
\[
                (j,\rho),\qquad 1\le\rho\le Q_0\exp(-G),
\]
by box and by the residue of \(\rho\alpha^{b(j)}\) modulo
\(Q_0\). One group has
\(N\gg_{m,s}\sqrt A\exp(-G)\ge c_{m,s}A^{1/4}\) members
for some \(c_{m,s}>0\). Its \(j\)'s are distinct, since for
fixed \(j\) the allowed \(\rho\)'s are distinct modulo \(Q_0\).
Their gcd with \(Q_0\) is the same for all \(\rho\), as
\(\alpha^{b(j)}\) is a unit there. Divide all corrections
\(\rho\) and \(Q_0\) by this common gcd, calling the new modulus
\(Q\) and keeping \(\rho\) for the new corrections. We now have
\[
 Q^d\mid c,\qquad 1\le\rho\le Q\exp(-G)=\exp(t),\qquad
 \rho\alpha^{b(j)}\ \text{constant and invertible modulo }Q .
\]

\paragraph{Choosing \(q\).}
Let \(J\) denote the selected set of \(j\)'s. We need a prime
\(d/4<q\le d\) for which the classes \(qj/A\) meet every open
arc of radius \(\xi=1/(4m)\) in \(\mathbb R/\Z\).
Here is a direct second moment argument. For fixed \(h\ge1\) put
\(S_h(r)=\sum_{j\in J}\exp(2\pi\mathrm i hrj/A)\).
Orthogonality over a period and periodicity give
\[
        \sum_{1\le r\le d}|S_h(r)|^2\le (A+d)hN ,
\]
since each \(j\) has at most \(h\) matches modulo \(A\)
after multiplication by \(h\).
Fix an integer \(L>1/\xi^2\). Except for
\(O_m((A+d)/N)\) integers \(r\le d\), all
\(|S_h(r)|<N/(4L)\) for \(1\le h<L\). For these good \(r\)
and every real \(\theta\), expansion of the square gives
\[
 \frac1N\sum_{j\in J}
 \frac1L\left|\sum_{h=0}^{L-1}
       \exp(2\pi\mathrm i h(rj/A-\theta))\right|^2
                    >\frac12 .
\]
Outside the indicated arc about \(\theta\), the individual
normalised squares are at most \(1/(4L\xi^2)\), by the
geometric sum formula. Thus no such arc is empty.

There are \(\gg d/\log d\) primes in \((d/4,d]\).
For completeness, writing \(\vartheta(n)=\sum_{p\le n}\log p\),
the primes between \(\lceil n/2\rceil\) and \(n\), excluding the
lower endpoint, divide \(\binom n{\lfloor n/2\rfloor}\).
Iteration gives \(\vartheta(n)\le2n\log2+O(\log n)\).
The same binomial is at least \(2^n/(n+1)\), and its valuation
at \(p\) is at most \(\lfloor\log n/\log p\rfloor\) by the
factorial formula. Hence
\(\vartheta(n)\ge n\log2-O(\sqrt n\log n)\) upon removing
higher prime powers. The asserted count follows by subtraction.
The exceptional integers are \(o(d/\log d)\), since
\(A/d=O(W)\), \(\log d=O(\log A)\) and
\(W=O_\varepsilon(\log A)\). The required prime therefore exists.

\paragraph{Final height comparison.}
Fix one selected pair \((j_*,\rho_*)\). For \(0\le i<m\)
choose a selected pair \((j_i,\rho_i)\) with
\(q(j_i-j_*)/A\) within \(\xi\) of \(i/m\) modulo one.
Set \(\lambda_i=(j_i-j_*)/A\) and
\(w_i=\alpha^{b(j_i)-b(j_*)}\).
We can choose \(v_i\equiv i\bmod m\) with
\[
           |\lambda_i-v_i/(mq)|\le1/(4mq).
\]
Since \(|\lambda_i|\le A^{-1/2}\), we have \(|v_i|\le mq/2\)
eventually. The selected congruences give
\(\rho_iw_i\equiv\rho_*\bmod Q\), and \(z-1=-c/b\)
is divisible by \(Q^q\) since \(q\le d\).

On \(\mathcal V\) the range of \(x+\lambda\cdot y\)
has length at most \(1+K/(mq)+K/(2mq)\le4\).
The exponent of \(\alpha_k\) in \(|z^xw^y|\) equals
\[
       e_k(x+\lambda\cdot y)+
           \sum_i y_i\big(b_k(j_i)-b_k(j_*)-\lambda_i e_k\big).
\]
The summands in parentheses are bounded in modulus by \(1/m\)
by the common box. Thus the range of this exponent has
length at most \(4|e_k|+2K/m\).
Subtracting each minimum exponent gives primitive integral
coordinates up to signs. Consequently
\[
               h\le4\log(ab)+2KW/m\le8H+2KW/m .
\]
Since \(H/q\le12W\) eventually, \(K/D\le2\) and
\(t\le3W\), inequality~\eqref{eq:radheight36} now yields
\[
 \varepsilon W/16\le G/2
      \le 103W/m+O_m(1).
\]
This contradicts the choice of \(m\).

Taking \(W=\log R\) gives the first assertion. Taking
\(W=s\log X\ge\log R\) and allowing arbitrarily small
\(\varepsilon>0\) gives the second, even for bounded \(R\).
Clearing denominators in \(u+v=1\),
removing the common factor and rearranging signs gives such
a coprime triple. Every prime exponent of \(u,v\) is bounded
in absolute value by \((\log c)/\log2\).
\end{proof}

For an actual computation on a given finite support one may
instead use the explicit bound of Gy\H ory and Yu~\cite[Theorem 1]{GY36}.
This separates the finite test from the asymptotic estimate.

\subsection{A height estimate for finitely many translates}

We use the interpolation method of Zhang and
Pasten~\cite{ZRad36,Pasten36} in the form proved in
Section~\ref{sec:smallrad36}. For a more general number field
claim see also T.~Tanaka's preprint
\href{https://hexagonmath.org/pdf/2612.02221v1}{\emph{An
Unconditional Sub-Exponential \(abc\) Inequality over Arbitrary
Algebraic Number Fields}}. The argument here needs neither
that claim nor a linear \(abc\) inequality.

\begin{lemma}\label{lem:heights88}
Fix \(K\) of degree \(d\), a finite set of at least \(d+1\)
distinct elements \(a\) of \(K\), and \(s\). Suppose all \(x-a\)
are nonzero and their finite divisors together are supported
above at most \(s\) rational primes at most \(X\). Then
the absolute logarithmic height of \(x\in K\) is at most
\(X^{o(1)}\), uniformly in these primes.
\end{lemma}

\begin{proof}
Use the absolute values of Theorem~\ref{th:cyclopair87},
normalised for the product formula. For a nonzero integral
ideal \(\mathfrak a\) write
\(L(\mathfrak a)=d^{-1}\log N\mathfrak a\).
Suppose along a sequence with \(W=\log X\to\infty\) that
\(H=h(x)\ge\exp(\epsilon W)\) for some \(\epsilon>0\).

At each archimedean embedding at most one of the shifts
can satisfy
\(
 |\sigma(x-a)|<c\max(1,|\sigma x|)
\)
for a sufficiently small fixed \(c>0\).
Indeed outside a fixed disc all the distances are large,
and inside it use the minimum spacing. Choose \(a\) avoiding
every such exception and choose a second shift \(a'\ne a\).
Put \(z_0=(x-a')/(a-a')\). Thus \(h(z_0)=H+O(1)\), and
\(1-z_0\) has finite positive valuation mass
\[
 \sum_{\mathfrak p}
       \max(0,\operatorname{ord}_{\mathfrak p}(1-z_0))
                          L(\mathfrak p)=H+O(1).
\]
This follows by computing the height of \(1/(1-z_0)\),
whose archimedean contribution is bounded. Allow also the
fixed primes in the shift differences.

Let \(h_K\) be the class number and \(\mu\) the number of
roots of unity in \(K\). Put \(z=z_0^{h_K\mu}\).
For each prime ideal in the divisor of \(z_0\) choose a
generator of \(\mathfrak p^{h_K}\) whose archimedean log
coordinates are \(O_K(1+L(\mathfrak p))\). This follows
by subtracting the weighted mean and reducing modulo the lattice
of ordinary units in the product formula hyperplane.
Together with fundamental units these give a list \(\alpha\)
of bounded length such that
\[
 z=\alpha^e,\qquad
 \sum_i h(\alpha_i)\ll W,\qquad
 \sum_i |e_i|h(\alpha_i)\ll H,\qquad
 H/W\ll A:=\max_i|e_i|\ll H .
\]
Indeed the contribution from the finite places satisfies
\[
 \sum |\operatorname{ord}_{\mathfrak p}(z_0)|L(\mathfrak p)
 \le 2h(z_0).
\] The remaining unit in the expression for
\(z_0^{h_K}\) has height \(O(H)\), so its coordinates in
the fixed unit lattice are \(O(H)\).
Raising to \(\mu\) removes the torsion. The lower bound
for \(A\) follows from \(h(z)=h_K\mu h(z_0)\).

Let \(C\ge1\) be fixed so large that the sum of
\(L(\mathfrak p)\) over the positive divisor of \(1-z_0\)
is at most \(CW\). Write
\[
 D_0=\lfloor H/(3CW)\rfloor,\qquad
 \mathfrak q_0=
   \prod_{\operatorname{ord}_{\mathfrak p}(1-z_0)>0}
   \mathfrak p^{\lfloor\operatorname{ord}_{\mathfrak p}(1-z_0)/D_0\rfloor}.
\]
Then \(L(\mathfrak q_0)\asymp W\) by the mass estimate
and rounding. All the \(\alpha_i\) are units at
\(\mathfrak q_0\) and \(z\equiv1\bmod\mathfrak q_0^{D_0}\).
The constants in these comparisons are independent of the
interpolation dimension \(m\) below.

Fix \(m\ge3\). For integers \(1\le j<\sqrt A\) round
\(je/A\) to an integral vector \(b(j)\). Group the errors
by boxes of side \(1/m\). Put
\[
 G=\min\{(\log A)/(4d),L(\mathfrak q_0)/2\}\gg_\epsilon W .
\]
For every \(j\) use all nonzero algebraic integers \(\rho\)
with every archimedean modulus at most
\(\exp(L(\mathfrak q_0)-G)\). By lattice counting there are
\(\gg_K N\mathfrak q_0\exp(-dG)\) choices. For fixed \(j\)
their products \(\rho\alpha^{b(j)}\) are distinct modulo
\(\mathfrak q_0\), by the norm bound on a difference.
Grouping also by this residue gives one box and residue
with a set \(J\) of \(\gg_m A^{1/4}\) distinct indices.

All the corrections in this group have the same ideal
\(\mathfrak g=(\rho,\mathfrak q_0)\).
Set \(\mathfrak q=\mathfrak q_0/\mathfrak g\).
Choose an integral ideal \(\mathfrak b\) of bounded norm
in the class of \(\mathfrak g\), coprime to \(\mathfrak q_0\).
Indeed one may fix in each class more pairwise coprime
representatives than the bounded number of primes in
\(\mathfrak q_0\), by ideal approximation.
Choose \(\gamma\) with \((\gamma)\mathfrak g=\mathfrak b\)
and every archimedean modulus
\(\ll_K\exp(-L(\mathfrak g))\), again by balancing with units.
After multiplying each correction by \(\gamma\), they are
integral, units at \(\mathfrak q\), and their products
with \(\alpha^{b(j)}\) agree modulo \(\mathfrak q\).
Their archimedean moduli are bounded by \(\exp(t)\) with
\[
             0\le t\le L(\mathfrak q)-G+O(1).
\]
In particular \(L(\mathfrak q)\gg_\epsilon W\).

Use the prime selection argument in the proof of
Lemma~\ref{lem:rad36} with \(D_0\) in place of its upper
endpoint \(d\). Indeed \(A/D_0=O(W)\),
\(\log D_0=O(\log A)\) and \(W=O_\epsilon(\log A)\), so
the same second moment excludes \(o(D_0/\log D_0)\) integers.
There is a prime \(D_0/4<q\le D_0\) such that the classes
\(qj/A\), \(j\in J\), meet every open arc of radius \(1/(4m)\).
Fix \(j_*\in J\). As there, choose \(j_i\in J\), \(0\le i<m\),
and put
\[
  \lambda_i=(j_i-j_*)/A,\qquad
  w_i=\alpha^{b(j_i)-b(j_*)},\qquad
  |\lambda_i-v_i/(mq)|\le1/(4mq),\qquad v_i\equiv i\bmod m.
\]
Here \(|v_i|\le mq/2\) for large \(X\).
Writing \(\rho_i,\rho_*\) for the corrected integers gives
\(\rho_i w_i\equiv\rho_*\bmod\mathfrak q\).

For clarity, the determinant estimate \eqref{eq:radheight36}
over \(K\) in this notation reads
\[
       \frac{L(\mathfrak q)-t}{2}
            \le \frac{h_*}{D}+\frac{t}{m+1}+O_m(1).
\]
Here \(D=(m+1)q,\ B=(m+2)q\), and \(h_*\) is the logarithmic
projective height of
\((z^u w^y)_{(u,y)\in\mathcal V}\) for the same evaluation
set with bound \(B\). To see this, use the rows of that proof
with \(b_{u,y}=z^{u+\lceil B/2\rceil}w^y\), without making
the vector primitive. The injectivity of rational evaluation
persists over \(K\) by rank, and row independence uses only
\(z\ne1\). At the primes of \(\mathfrak q\) the binomial row
subtraction gives divisibility by
\(\mathfrak q^{\sum_\beta(D-|\beta|)}\) with local unit
denominators. There the local maximum of the \(b_{u,y}\)
is one. At every other finite place the determinant is bounded
by this local maximum raised to the number of second rows.
At infinity use the same row estimates with the local
maximum, the bound \(\exp(t)\) on each correction, and
the normalised archimedean weights. The product formula for
the nonzero minor now gives precisely the displayed estimate.

On \(\mathcal V\) the range of \(u+\lambda\cdot y\) has
length at most four. Hence the exponent of each \(\alpha_i\)
has range of length at most \(4|e_i|+2B/m\) by the common
error box. Translating each exponent interval to start at
zero only rescales the projective vector. Therefore
\[
       h_*\le\sum_i(4|e_i|+2B/m)h(\alpha_i)
             \ll H+BW/m .
\]
Since \(H/q\ll W\), the determinant estimate gives
\(G/2\le C'W/m+O_m(1)\) with \(C'\) independent of \(m\).
Choosing \(m\) sufficiently large and then letting \(X\)
grow gives the required contradiction.
\end{proof}

\section[Two witnesses without rational denominators]{Two witnesses with no new denominators in proper subfields}
\label{sec:units88}

We now change which primes we invert. At a rational prime
we use just one prime ideal of residue degree one. This
allows the variable selecting a computation to range over
the whole number field. In particular it need no longer be
rational. We use Kai's theorem on prime elements in linear
patterns~\cite[Theorem 1.1]{Kai88}.

\begin{definition}\label{def:thin88}
For a number field \(K\) and a set \(S\) of nonzero prime
ideals put
\[
 B_S=\{u\in K:\operatorname{ord}_{\mathfrak p}u\ge0
                           \text{ for every }\mathfrak p\notin S\}.
\]
A program takes its arguments in \(K\) as tuples of rational
coordinates in an integral basis. Write \(W_i(\mathbf t)\)
for the set of distinct natural numbers it prints.
\end{definition}

\begin{theorem}\label{th:units88}
For every number field \(K\) and every computable nondecreasing
unbounded \(b:\mathbb N\to\mathbb N\) there is an infinite
recursive set \(S\) of principal prime ideals of degree one
over distinct unramified rational primes, with
\[
  \#\{\mathfrak p\in S:N\mathfrak p\le X\}\le b(\lfloor X\rfloor)
   \quad(X\ge1),\qquad
  \sum_{\mathfrak p\in S}(N\mathfrak p)^{-\epsilon}<\infty
                       \quad(\epsilon>0).
\]
Write \(B=B_S\). Then \(B\cap L=\mathcal O_L\) for every
proper subfield \(L\) of \(K\). For \(k\ge2\) there is
one integer polynomial \(P_k(c,Z_1,\ldots,Z_{k-1},V)\)
of degree \(2k\) in the witnesses and linear in \(V\).
For every program \(i\) and arity \(r\ge1\) one can compute an
integer polynomial \(J_{i,r}\) such that for all
\(\mathbf t\in B^r\),
\begin{equation}\label{eq:count88}
 \#\{(\mathbf Z,V)\in B^k:
         P_k(J_{i,r}(\mathbf t),\mathbf Z,V)=0\}
                 =\#W_i(\mathbf t).
\end{equation}
The polynomials may be chosen independently of \(b\).
Each fibre at \(c\in B\) is smooth, geometrically integral and rational,
and admits no nonconstant morphism from the affine line over
an algebraic closure. Every infinite subset of its \(B\)-points
is Zariski dense.
\end{theorem}

\begin{example}\label{ex:units88}
Let \(K=\Q(\mathrm i)\), with \(\mathrm i^2=-1\).
The factorisation \(13=(3+2\mathrm i)(3-2\mathrm i)\)
illustrates the choice at a split prime. Inverting the first
factor gives \((3-2\mathrm i)/13\), but \(1/13\) has
valuation \(-1\) at the other factor. The example illustrates
the valuation argument only. The construction will start
above a much larger cutoff. On its ring \(B\), the program
accepting just \(a+b\mathrm i\) with \(a,b\in\Z\) and
\(b=2a\) can print \(0,1,1\) on acceptance. The quartic
then has two solutions at \(3+6\mathrm i\) and none at
\(3-6\mathrm i\), although its coefficients are integers.
Conjugation does not preserve \(B\).
\end{example}

\subsection{Two unit conditions}

The role of the next lemma is to keep the witness degree
independent of \([K:\Q]\). With many translates we could use
Lemma~\ref{lem:heights88} directly. With just two, an
archimedean estimate replaces the choice of a translate.

\begin{lemma}\label{lem:twounits88}
Fix \(K\), \(0\ne\Delta\in\Z\) and \(s\). If \(u,u+\Delta\)
are nonzero and their finite divisors are supported above at
most \(s\) rational primes at most \(X\), then
\(h(u)\le X^{o(1)}\) uniformly, for the absolute logarithmic
height.
\end{lemma}
\begin{proof}
Suppose \(H=h(u)\ge X^\epsilon\) along a sequence, and
put \(W=\log X,\ z_0=-u/\Delta\). As in the generator
construction of Lemma~\ref{lem:heights88},
\(z_0^{h_K\mu}\) is a product of a bounded number of
algebraic numbers of heights \(O(W)\) with integer
exponents \(O(H)\). Here \(h_K\) is the class number
and \(\mu\) is the number of roots of unity in \(K\).
The fixed prime divisors of \(\Delta\) are harmless.
At any embedding \(\sigma\), if \(|1-\sigma z_0|<1/2\),
apply Matveev's complex logarithm bound
\cite[Corollary 2.3]{Matveev88} to the logarithm of the
product. Use principal logarithms of the factors and add
an integer multiple of \(\log(-1)=\mathrm i\pi\) to take
the principal argument, with coefficient \(O(H)\).
The form is nonzero since \(h(z_0)=H+O(1)\).
The bound gives
\[
     \log^+ |1-\sigma z_0|^{-1}
                 \ll W^{O(1)}\log(2H)=o(H).
\]
Indeed sufficiently close to one the resulting logarithm
has modulus \(O_K(|1-\sigma z_0|)\), and outside that
neighbourhood the assertion is immediate.
Computing the height of \(1/(1-z_0)\) therefore gives
\[
 \sum_{\mathfrak p}\max(0,\operatorname{ord}_{\mathfrak p}
                (1-z_0))L(\mathfrak p)=H+o(H),
 \qquad L(\mathfrak p)=[K:\Q]^{-1}\log N\mathfrak p .
\]
The support of \(1-z_0\) also has bounded size.
From the choice of \(D_0=\lfloor H/(3CW)\rfloor\)
onwards the proof of Lemma~\ref{lem:heights88} now applies
verbatim. The rounded ideal still has logarithmic norm
between constant multiples of \(W\), since the change
in the mass divided by \(D_0\) is \(o(W)\). This gives the
same contradiction.
\end{proof}

\paragraph{Choice of residue classes.}
Write \(d=[K:\Q]\). Use Theorem~\ref{th:cyclopair87}
with \(n=d\) and outer exponent \(\ell\) a sufficiently
high power of one prime \(l>\max(3,d+1)\). This meets
\eqref{eq:reserve87} by leaving at least one sufficiently
large divisor after the allowed deletions.
Take its inner exponent parameter \(a\) at least
\(2+v_2(d)\). Choose distinct primes \(q\ge5\) and
\(\beta\equiv1\bmod4\) away from \(2,3,l\) and the
discriminant of \(K\). Put
\[
   \Delta=2^{a+1}3lq\beta,\qquad
   D>d(d+1),\qquad D\equiv0\bmod\#(\mathcal O_K/\Delta)^\times .
\]
In particular \(D\) is even. Choose a unit class
\(\gamma\bmod\Delta\mathcal O_K\) equal to \(5\) modulo
\(2^{a+1}\), a rational primitive root modulo \(l\), and
one modulo \(3q\). At \(\beta\) give it nonsquare norm.
This is possible by surjectivity of each finite field norm
in the unramified product. For a generator in this class
of positive field norm a rational prime \(p\), we have
\[
 v_2(p-1)=2+v_2(d),\qquad p\not\equiv0,1\bmod l,
 \qquad \left(\frac{-\beta}{p}\right)=-1 .
\]
The first assertion follows from \(p\equiv5^d\bmod 2^{a+1}\)
by successive squaring. The last follows by reciprocity since
\(p\equiv1\bmod4\). Thus the pairing theorem applies to
all the prime ideals we shall use. Require their norms to
exceed \(10+\Delta+d\), and exclude ramification.

\paragraph{The polynomial.}
Fix \(m=k-1\) and take nonzero integer weights \(c_j\) of
absolute value at most two and sum one. For odd \(m\)
use \(1\) followed by pairs \(1,-1\), and for even \(m\)
use \(2,-1\) followed by such pairs.
Choose an even \(M>2m+2\).
The positive labels \(L_j=L(k,j)\) are injective, computable
with a decidable range and computable inverse. Start them
above the orders at one fixed prime over \(q\) of all nonzero
\(u-1\) with \(u,u+\Delta\in\mathcal O_K^\times\).
This finite list is effective by the two-term unit equation
bound~\cite[Theorem 1]{GY36}, after allowing the primes of
\(\Delta\).
For \(t\in B\) put
\begin{align*}
 C(t)&=(1+\Delta)^2 q^M(1+2qt)^D,\\
 H(t)&=\prod_{j=1}^{d+1}(1+\beta j^2 C(t)^2),\\
 x_j&=1+\Delta H(t) q^{L_j}(1+qZ_j),\qquad
 w=\sum_{j=1}^m c_jx_j .
\end{align*}
Set
\begin{equation}\label{eq:primegraph88}
    P_k(t,\mathbf Z,V)=
       V\big(1+C(t)(w-1)\big)
                     \prod_{j=1}^m x_j(x_j+\Delta)-1 .
\end{equation}
No factor of \(H(t)\) vanishes, since \(-\beta\) has odd
valuation at every prime over \(\beta\), and \(C(t)\ne0\)
by integrality at \(q\).
For every solution, all factors multiplied by \(V\) are
units. At every prime over \(q\),
\(\operatorname{ord}(x_j-1)=1+L_j\), since \(q\) is
unramified and \(H(t)\equiv1\bmod q\). Thus an entry
determines its position and \(k\). The map \(t\mapsto C(t)\)
is injective on \(B\). Equal values give a root of unity
as the ratio of the two factors \(1+2qt\). It is one
modulo \(q\mathcal O_K\), hence one by the norm bound
\(2^d<q^d\) for the difference from one.

\paragraph{Bounding all possible arguments.}
Write \(\mathcal H(y)=\exp h(y)\). For each \(\mathfrak p\)
in the support, \(1+\beta j^2 C^2\) has order
\(2\min(0,\operatorname{ord}_{\mathfrak p} C)\).
This uses the nonsquare condition and the cutoff on \(p\).
At each archimedean embedding, for all but at most one
\(j\in\{1,\ldots,d+1\}\),
\[
 |1+\beta j^2(\sigma C)^2|\ge c_0\max(1,|\sigma C|)^2
\]
with an effective \(c_0>0\). Indeed on the unit disc subtract
two such expressions after division by the respective \(j^2\),
and outside it use \(\beta|\sigma C|^2-1\).
Choose a single \(j\) good at every embedding.
For \(y\in B\setminus\{0\}\) put
\(N^+(y)=\prod_{\mathfrak p}
 (N\mathfrak p)^{\max(0,\operatorname{ord}_{\mathfrak p}y)}\).
By the product formula, the norm of the positive divisor
of this good factor, all of it outside \(S\), is at least
\(c_0^d\mathcal H(C)^{2d}\).
For a solution the factor divides every \(x_i-1\) outside
\(S\). The elementary height inequalities for a power and
an invertible affine map therefore give
\begin{equation}\label{eq:heightunits88}
      \mathcal H(t)^{2dD}\ll N^+(x_i-1).
\end{equation}
The constant depends effectively on \(K,k\) and the fixed
choices. The bound holds even if more permitted primes
are subsequently inverted.

For finite support \(T\), list all \(u\) with
\(u,u+\Delta\in B_T^\times\) by the same unit equation
bound as before. The value \(u=1\) is impossible by the
cutoff on \(1+\Delta\). The labels give a finite list
of possible tuples across \emph{all} \(k\), and
\eqref{eq:heightunits88} gives a finite computable list of
arguments for each. Indeed the number of elements of \(K\)
of height \(\mathcal H\le Y\), \(Y\ge1\), is \(O_d(Y^{d(d+1)})\).
Their primitive minimal polynomials have degree at most \(d\)
and coefficient sizes at most \(2^d Y^d\) by the product
formula for the height in terms of conjugates and the leading
coefficient. Round the bounds outwards and list all roots in
\(K\). The entries and argument determine the witnesses by
division. Their finite divisors decide ring membership.
Thus for tuples using only old entries there is a finite
list of primes outside which adjoining new primes cannot
supply any new solution.

\subsection{Adding one solution}

Fix a finite support \(T\) already constructed and \(t\in B_T\).
The chosen generators of the primes have class \(\gamma\)
and are positive at all real embeddings.
Write \(C(t)=a_0/d_0\) in coprime integral elements by taking
\(d_0\) to be the product of those generators raised to the
denominator orders. The orders are multiples of \(D\),
since the fixed factors of \(C\) and \(2q\) are prime to \(T\).
Thus \(d_0\equiv1\bmod\Delta\), and \(d_0,a_0\)
are positive at real embeddings.
In \(m+1\) variables over \(\mathcal O_K\) seek prime
elements on the forms
\begin{equation}\label{eq:formsunits88}
 Q,\quad A_i,\quad A_i+\Delta Q\quad(1\le i\le m),\quad
   d_0Q+a_0\left(\sum_i c_i A_i-Q\right).
\end{equation}
Require \(Q\equiv\gamma\bmod\Delta\) and, outside \(T\),
\[
 A_i\equiv(1+\Delta H(t) q^{L_i})Q
           \pmod{\Delta H(t)q^{L_i+1}} .
\]
Require \(Q\) to be a unit at all the prescribed primes.
Every form has class \(\gamma\) modulo \(\Delta\).

At prescribed primes outside \(\Delta\), \(A_i\equiv Q\)
and \(1+\Delta\) is a unit, since \(H(t)\equiv1\) at any
prime dividing \(1+\Delta\). Thus all forms are local units.
At unprescribed primes away from \(d_0(1+\Delta)\) take
\(Q=A_i=1\). At primes dividing \(1+\Delta\), the last
form reduces to \(d_0Q\) and the \(A_i\) can avoid \(0,1\)
with \(Q=1\), as these primes are odd. At a prime dividing
\(d_0\) take \(Q=1\) and all \(A_i=1+v\), choosing \(v\)
outside \(0,-1,-1-\Delta\). The last form reduces to
\(a_0v\). This proves local admissibility.

The forms are pairwise nonproportional. When \(m=1\)
the last root in \(A_1/Q\) is \(1-1/C(t)\), of order
\(-M\) above \(q\). For \(m>1\) all the \(A_i\) occur in
that form. Choose a fixed small convex box in the space
of integral basis coordinates about \(Q=1,A_i=2\), so all
forms at every embedding have modulus bounded away from
zero and at real places are positive. Dilate by \(X\).
Impose the required congruences by one lattice coset in
each variable, fixing a permissible unit value of \(Q\)
locally. Kai's Theorem 12.1 and Remark 12.3~\cite{Kai88}
give, with \(u=d(m+1)\),
\begin{equation}\label{eq:countprimes88}
             \gg X^u/(\log X)^{2m+2}
\end{equation}
tuples with distinct rational prime norms.
Indeed the coset substitution is invertible over \(\Q\)
in lattice coordinates. On the kernel of one linear part
another has full rational rank \(d\) by independence over
\(K\). The local factors are positive by the checks above
and the Chinese remainder theorem. The norm of each value
is comparable with \(X^d\). Among prime ideal powers, values
whose norm is a proper prime power cost \(O(X^{d/2}\log X)\)
possibilities for a single form. There are at most \(d\)
prime ideals over a rational prime, and only boundedly many
associates per ideal in the box since their quotients are
units bounded in all embeddings. Each value fixes one
variable given the others. Equal norms cost \(O(X^{u-1})\)
by the polynomial grid bound, since on the kernel of one
form the other can be nonzero. These losses remain negligible
with logarithmic weights.

\paragraph{Identities forced by the new units.}
In the ratios \(z_i=A_i/Q\) write
\[
                Y=1+C(t)\left(\sum_i c_i z_i-1\right).
\]
Suppose two rational functions \(U,U+\Delta\) are both
products of integer powers of \(z_i,z_i+\Delta,Y\) times
\(T\)-units. Then either both are constant or
\begin{equation}\label{eq:rigidunits88}
                   U=z_i\quad\text{or}\quad U=-\Delta-z_i.
\end{equation}
Here is a direct proof. Write \(U=P/R,\ U+\Delta=P'/R\)
using a common product of the pole factors, with
the factors normalised as displayed. The three products
are pairwise coprime, and \(P'-P=\Delta R\).
In the nonconstant case their maximum degree \(e\)
is at most \(2m+1\). Restrict to a general affine line,
which preserves degrees and avoids simultaneous zeros.
The three fibres over \(0,-\Delta,\infty\) together have at
most \(2m+2\) points including infinity, and at least
\(e+2\) by Riemann--Hurwitz.

Compare the top degree \(e\) terms at a prime over \(q\),
using the minimum order of the coefficients of each form.
The first two orders when present are \(M\) times the
respective exponents of \(Y\), by multiplicativity of the
Gauss valuation. The third is one modulo \(M\). The minimum
must occur twice, so both \(P,P'\) have degree \(e\)
and equal exponents of \(Y\), necessarily zero.
Modulo that prime they are equal monomials up to their
unit coefficients. Thus each active coordinate occurs
in both with equal exponent \(v>0\), using opposite shifts.
No such coordinate occurs in \(R\).

Specialise one active coordinate to the root of its factor
in \(P\). When \(m>1\), every factor of \(R\) remains
nonconstant and coprime to every remaining factor of \(P'\).
For \(Y\) this follows from the number of remaining variables,
or from the negative order of its remaining root above \(q\)
if just one remains. Hence \(R=1\) and there is no other
active coordinate. When \(m=1\), \(R\) is a power of \(Y\),
which is a unit above \(q\) at the chosen endpoint.
In both cases the order comparison there gives \(v=1\).
In the latter case, \(Y\) vanishes modulo every prime above
two at the endpoint, as \(C(t)\equiv1\bmod2\) and both
endpoints are even. Dividing the specialised identity by
\(\Delta\) shows \(R\) is a unit there, so again \(R=1\).
The two affine possibilities are exactly \eqref{eq:rigidunits88}.

\paragraph{Excluding unintended solutions.}
Adjoin the prime ideals of the forms, obtaining \(T'\).
Every \(T'\)-unit is a \(T\)-unit times a product of integer
powers of the new elements, since their ideals are distinct
primes. By Lemma~\ref{lem:twounits88} the possible entries
\(U,U+\Delta\in B_{T'}^\times\) have logarithmic height
\(X^{o(1)}\). Their exponents at the new primes have
absolute value \(X^{o(1)}\). Removing the corresponding
powers of elements of height \(O(\log X)\) leaves \(T\)-units
of height \(X^{o(1)}\). There are \(X^{o(1)}\) such units
since the old generators are fixed and the logarithmic
embedding modulo torsion is a lattice.

For each choice substitute the forms for the new elements
in the relation between the two units. If this is not an
identity, clearing denominators excludes \(O(X^{u-1+o(1)})\)
tuples in total by the grid bound. Indeed the degrees and
number of polynomials are \(X^{o(1)}\), and passing from
\(K\)-variables to integral basis coordinates preserves
nonzero polynomials by dominance. In an identity the two
homogeneity degrees are zero by simultaneous rescaling.
Divide by the appropriate powers of \(Q\) and absorb
\(d_0\) into the \(T\)-units. A constant uses no new factors
by unique factorisation. Otherwise \eqref{eq:rigidunits88}
applies, and \(-\Delta-z_i\) reduces to \(-1\) above \(q\),
so it cannot be used as an entry. Thus the only possible
new entries are the \(z_i\). They are new because of the
prime denominator \(Q\), and have the intended labels.

By \eqref{eq:heightunits88} and the finite list argument,
choosing the new norms large enough excludes changes using
only old entries. Any new solution must therefore use the
current \(k\), with \(z_i\) in a nonempty set \(I\) of
positions and fixed old entries \(\xi_i\) in the others.
For a possible new argument \(t'\) we have
\[
 \mathcal H(t')^{2dD}\ll N^+(z_i-1)
       \le |N_{K/\Q}(A_i-Q)|\ll X^d \qquad(i\in I).
\]
There are \(O(X^\delta)\) possibilities, with
\(\delta=d(d+1)/(2D)<1\). This bound lists elements of
the fixed field before specifying the new primes. Keep
only those integral above \(2q\).
The remaining test is that
\[
  1+C(t')\left(\sum_{i\in I} c_i A_i/Q+
                          \sum_{i\notin I} c_i\xi_i-1\right)
\]
be a \(T'\)-unit. Its logarithmic height is \(O(\log X)\).
As above this leaves only \((1+\log X)^{O(1)}\) unit
expressions per candidate. Nonidentities cost
\(O(X^{u-1+\delta}(1+\log X)^{O(1)})\) points in total.

In an identity the numerator after multiplication by \(Q\)
is proportional to one of the prime forms. It involves an
active coordinate, and in the singleton case its root in
that coordinate has order \(-M\) above \(q\), since all old
entries are integral there. Thus it must match the last form
of \eqref{eq:formsunits88}. This forces all coordinates active.
Setting all \(A_i=Q\) fixes the scalar, and comparison gives
\(C(t')=C(t)\), hence \(t'=t\). Conversely the required
solution exists. The congruences give \(Z_i\) outside \(T'\)
integrally, and the product defining \(V^{-1}\) is a unit.
A prescribed finite list of nonzero polynomials in the
ratios can also be avoided at cost \(O(X^{u-1})\). All
losses are smaller than \eqref{eq:countprimes88} for large \(X\).

\begin{proof}[Proof of Theorem~\ref{th:units88}]
Use the pairing polynomial of Theorem~\ref{th:cyclopair87}
in a fixed binary tree and pair the result with an ordinary
integer code for \((i,r)\). This gives \(J_{i,r}\) with
disjoint injective images on the eventual ring. At every
stage enumerate requests over the current finite localisation
by dovetailing the programs on its tuples, including all
\(k\ge2\). For each distinct output request one solution at
\(t=J_{i,r}(\mathbf t)\) for that \(k\). Suppress duplicates,
and serve the first waiting request if any. This schedule
uses no oracle for the final support. Each tuple uses finitely
many denominators. Use the first stage-many programs,
tuples in a fixed enumeration of \(K\), values of \(k\)
and computation steps, testing membership in the current ring.

There are no solutions at the start by the label choice.
For each request search for a block as above by enumerating
integral tuples, checking the congruences, prime ideals,
signs and avoidance, and comparing the complete finite
solution lists before and after adjoining the block.
The exclusions prove termination, without an effective error
term for the prime asymptotic. Require the new norms to
exceed all old ones, the stage number, \(2^{j^2}\) and a
cutoff at which \(b\) reaches \(j\), where \(j\) is the
total size after the block. This proves recursiveness and
both sparsity bounds. The support is infinite since some
program prints infinitely many distinct numbers. Every
eventual solution occurs at a finite stage. This proves
\eqref{eq:count88}.

At fixed input the \(x_i\) are invertible affine coordinates.
The equation is a graph over the complement of the \(2m+1\)
hyperplanes, so is smooth, geometrically integral and rational
of degree \(2m+2\). Each \(x_i\) is a unit, hence constant on
any affine line mapping into the graph. At stage \(n\)
avoid in the new ratios the first \(n\) nonzero polynomials
in \(m\) variables over \(K\) in a fixed enumeration.
Since the ratios on the new solution are precisely its
\(x_i\), any proper closed subset of a fixed fibre contains
only finitely many of its ring points. For coefficients
over an algebraic closure take a product of conjugates.

Finally suppose \(\mathfrak p\in S\) lies over
\(\mathfrak l\) in a proper subfield \(L\).
Its relative ramification index and residue degree are one.
Since \([K:L]>1\), another prime of \(K\) lies over
\(\mathfrak l\). That prime is not inverted, so an element
of \(B\cap L\) has nonnegative order at \(\mathfrak l\).
All other primes of \(L\) give the same integrality
immediately.
\end{proof}

\begin{corollary}\label{cor:units88}
On \(B\) all computably enumerable predicates have
single-fold definitions by quartics in two witnesses.
This witness count is optimal in general. A finite system
of polynomial equations over \(B\) can be replaced by a
single integer polynomial with two witnesses preserving
its solution count at every input. The same representations
exist with three witnesses of total witness degree six and
four of total witness degree eight.
\end{corollary}
\begin{proof}
Print zero once on acceptance. For a system enumerate
solutions in the recursive ring, printing a distinct natural
number for each tuple. For the lower bound, factor a
univariate polynomial over \(K\) and test its roots in
\(B\), handling the zero polynomial separately. Thus one
witness cannot represent the halting set on ordinary
integer inputs.
\end{proof}

For \(K\ne\Q\) this gives equations with integer coefficients
and integer inputs on a ring having no extra rational numbers.
It does not give witnesses in \(\Z\). Indeed for ordinary
integer inputs any solution of \eqref{eq:primegraph88} over
\(\mathcal O_K\) would give an entry with both translates
ordinary units, contrary to the starting labels. More
generally for inputs in a proper subfield the witnesses
together with the inputs must generate \(K\), by the
intersection assertion and the same argument.

\begin{example}\label{ex:prime88}
To see the four prime forms directly, use small illustrative
constants \(\Delta=10,\ q=5,\ C=25,\ H=1,\ L_1=1\) and \(m=1\)
in the algebraic identities. These are not the full parameter
choices of the theorem. In the Gaussian integers put
\[
 Q=3+2\mathrm i,\quad R=2-\mathrm i,\quad
 A=Q+50(Q+5R)=653-148\mathrm i .
\]
The norms of \(Q,A,A+10Q,Q+25(A-Q)\) are respectively
\(13,448313,482873,278207513\), all prime.
On inverting these four elements take
\[
 Z=R/Q,\qquad x=A/Q,\qquad
 V=\frac{Q^3}{A(A+10Q)(Q+25(A-Q))}.
\]
Then \(x=1+50(1+5Z)\) and \(Vx(x+10)(1+25(x-1))=1\).
The reductions of \(\mathrm i\) at the four primes are
\(5,396822,471561,7942428\), respectively. At the other
prime above each norm the corresponding element is a unit.
The script \path{verification88/units88.py} checks these
claims and the nonsquare calculation for \(9861\) triples
\((p,j,c)\) with \(7\le p<350,\ p\equiv1\bmod4\),
\((\frac{-5}{p})=-1,\ 1\le j\le3\) and \(c\bmod p\).
\end{example}

\section[Counting on plane cubics]{Prescribing solution counts on a plane cubic}
\label{sec:cubic88}

We can remove the third linear factor from the quartic in
two witnesses. We vary the distance between the two remaining
zeros and impose a congruence at a high power of that distance.
The quotient of the two units detects an unwanted point even
when their common scale has changed.

\begin{theorem}\label{th:cubic88}
For every number field \(K\) the conclusions of
Theorem~\ref{th:units88} for \(k=2\) hold with witness
degree three on a separately constructed support.
In particular the ring \(B\) is recursive, satisfies
\(B\cap L=\mathcal O_L\) for every proper subfield \(L\)
and admits single-fold definitions of all computably
enumerable predicates by one integer equation in two
witnesses, linear in the second. Every fibre at a ring
input is isomorphic over \(K\) to the projective line
with three rational points removed.
\end{theorem}

\subsection{The distance and the ratio}

Retain the residue conditions of Section~\ref{sec:units88}.
Write \(d=[K:\Q]\). With the prime \(\beta\) chosen there
let
\[
 G(X)=\prod_{j=1}^{d+1}(1+\beta j^2 X^2),\qquad
 g(t)=G(1+qt),\qquad f(t)=\Delta g(t)^{3D}.
\]
Choose the unramified prime \(q\) after \(\beta\) and
outside the prime divisors of \(6l\beta G(1)G'(1)\).
We may increase the power of two in \(\Delta\), extending
the class of the prime generators by the same scalar \(5\)
at two. This preserves the conditions for pairing. Use the
larger cutoff on the inverted primes as well.
Here \(D\) is chosen after the final choice of \(\Delta\)
and is a multiple of the exponent of
\((\mathcal O_K/\Delta\mathcal O_K)^\times\).
At primes above \(q\), \((G(X)-G(Y))/(X-Y)\) takes unit
values when \(X,Y\equiv1\bmod q\), by its value at \((1,1)\).
Thus \(g\) is injective on \(B_S\). If \(f(t')=f(t)\),
then \(g(t')/g(t)\) is a root of unity congruent to one
modulo \(q\) at every place over \(q\), hence one by the
norm bound. Thus \(f\) is injective too. For any \(t,t'\)
in this ring \(f(t')/f(t)\equiv1\bmod q\) locally there.

Define
\[
         M(t)=d^{-1}\log N^+(f(t)).
\]
For every permitted support \(S\), finite or infinite,
\(f(t)\ne0\), and no prime of \(S\) has positive order on it.
Indeed at such a prime each factor of \(g\) has order
\(2\min(0,\operatorname{ord}_{\mathfrak p}(1+qt))\).
The good-factor estimate preceding \eqref{eq:heightunits88}
applies with \(C=1+qt\). Every factor has nonnegative
order outside \(S\). We obtain
\[
 M(t)\ge\log\Delta+3D(\log c_0+2h(1+qt)),
 \qquad h(f(t))\le C_1 M(t)
\]
where the first estimate can also be used with the
parenthesis replaced by its positive part, since
\(N^+(g(t))\ge1\). In particular \(M(t)\ge1+6h(t)\)
by choosing \(\log\Delta\ge1+6\log(2q)-3\log c_0\)
with \(c_0\le1\), using \(h(1+qt)\ge h(t)-\log(2q)\)
and \(D\ge1\). This gives the second estimate with
effective \(C_1\).

For an integer \(b_0>2C_1+14\) put
\begin{equation}\label{eq:cubic88}
 x=1+f(t)^{b_0}(1+qZ),\qquad
 y=x+f(t),\qquad P(t,Z,V)=Vxy-1.
\end{equation}
At any solution \(x,y\) are units and \(x\ne1\).
Writing \(z=y/x\), the height of \(x-1\) is at least
\(b_0 M(t)\) by divisibility outside \(S\). As
\(x=f(t)/(z-1)\), we have
\begin{equation}\label{eq:large88}
 h(z)\ge (b_0-C_1) M(t)-2\log2> 10 M(t).
\end{equation}
On the other hand the positive divisor of \(z-1\) outside
\(S\) is exactly that of \(f(t)\). With absolute values
normalised as before this gives
\begin{equation}\label{eq:mass88}
 h(1-z)=M(t)+
       \sum_{v\in S\cup V_\infty}\log^+ |1-z|_v^{-1}.
\end{equation}

For a fixed finite \(T\) and \(z\in B_T^\times\setminus\{1\}\),
the sum in \eqref{eq:mass88} over \(T\cup V_\infty\) is
at most \(C_T\log(2+h(z))\) with effective \(C_T\).
This is the logarithmic forms bound of Evertse and Gy\H ory
as stated in \cite[Proposition 5]{Gyory88}, with \(\alpha=1\)
and fixed generators of the unit group modulo torsion.
A finite unit group is immediate. Consequently the entire
list of \((t,Z,V)\) over \(B_T\) is finite and computable.
Indeed \eqref{eq:large88}--\eqref{eq:mass88} bound \(h(z)\)
effectively since \(h(1-z)\ge h(z)-\log2\). Then \(h(t)\)
is bounded, and the two elements determine both witnesses.
The bound for \(h(z)\) is independent of \(b_0>C_1+14\).
For the empty support increase \(b_0\) so that
\eqref{eq:large88}, using \(M(t)\ge1\), excludes that
entire bounded range.

\begin{lemma}\label{lem:ratio88}
When the size of the finite support stays bounded and
its prime norms are at most \(X^{O(1)}\), all solutions
have \(h(z),h(t),h(x),h(y)\le X^{o(1)}\).
\end{lemma}
\begin{proof}
Suppose \(H=h(z)\ge X^\epsilon\) along a sequence.
The archimedean contribution in \eqref{eq:mass88} is
\(o(H)\), by the same logarithmic forms argument as
in Lemma~\ref{lem:twounits88}. The bases have heights
\(O(\log X)\) because \(z\) is a unit on a bounded number
of primes. The finite mass in \eqref{eq:mass88} on the
support alone is therefore between \(H/2\) and \(2H\).
Use the determinant argument of Lemma~\ref{lem:heights88}
with \(z_0=z\), using only this part of the positive divisor
of \(1-z\) to form \(\mathfrak q_0\). More explicitly,
if the sum of the \(L(\mathfrak p)\) on the support is
at most \(C\log X\), use \(D_0=\lfloor H/(6C\log X)\rfloor\).
Rounding loses at most \(C\log X\) in \(L(\mathfrak q_0)\),
which remains comparable to \(\log X\).
The bases for \(z_0^{h_K\mu}\) are units there, and the
remaining determinant proof only uses the resulting
congruence, the bounded number of primes in this ideal
and the generator bounds for \(z_0\). No control on
the number of primes of \(1-z_0\) off the support is
needed. The same contradiction bounds \(h(z)\).
Now use \eqref{eq:large88} and \(x=f(t)/(z-1)\).
\end{proof}

\subsection{A sieve for the quotient}

Fix an old finite support \(T\) and a desired input \(t\in B_T\).
Write \(f(t)=a_0/d_0\) in coprime integral elements by using
the old generators for the denominator, as in
\eqref{eq:formsunits88}. Thus \(d_0\equiv1\bmod\Delta\)
by the exponent \(3D\), \(a_0\equiv0\bmod\Delta\), and both
elements are positive at every real embedding. Seek prime
values of
\begin{equation}\label{eq:triple88}
                   Q,\quad A,\quad d_0 A+a_0 Q
\end{equation}
with \(Q\equiv\gamma\bmod\Delta\), and away from \(T\)
impose
\[
     A\equiv(1+f(t)^{b_0})Q\bmod q f(t)^{b_0},
\]
taking \(Q\) a local unit at these prescribed primes.
All forms have class \(\gamma\). At a prescribed prime
\(A\equiv Q\), \(a_0\equiv0\) and \(d_0\) is a unit.
At a prime dividing \(d_0\) take \(A=Q=1\). Elsewhere
take \(Q=1\) and avoid the two forbidden values of \(A\),
possible since all dyadic primes were prescribed.
The preceding prime count therefore gives
\(\gg X^{2d}/(\log X)^3\) tuples with distinct prime norms
of size comparable to \(X^d\).
Let \(T'\) adjoin their prime ideals. The intended solution
has
\[
              x_0=A/Q,\qquad z_0=1+f(t)Q/A .
\]
The congruences supply \(Z\) and \(x_0,x_0+f(t)\) are units.

Consider a solution at some \(t'\in B_{T'}\) and denote
its first unit by \(x'\) and its quotient by \(z'\).
Lemma~\ref{lem:ratio88} and the fixed unit lattice, exactly
as in Section~\ref{sec:units88}, leave \(X^{o(1)}\)
possibilities for multiplicative expressions \(\mathcal X,\mathcal Z\)
specialising to \(x',z'\). They are products of integer powers
of the three forms times old units. Their absolute exponents
and the logarithmic heights of their scalar factors are
\(X^{o(1)}\). A necessary condition is
\begin{equation}\label{eq:power88}
             \mathcal X(\mathcal Z-1)/\Delta
                         \ \text{specialises to a cube in }K .
\end{equation}
The following argument gives uniformity as the powers vary.

\begin{lemma}\label{lem:sievecubic88}
Except on \(O(X^{2d-1/5+o(1)})\) tuples in total,
\eqref{eq:power88} with \(\mathcal Z\) nonconstant requires
that \(\mathcal Z\) be a fractional linear function of
\(s=A/Q\) taking \(0,-f(t),\infty\) bijectively onto
\(0,1,\infty\).
\end{lemma}
\begin{proof}
Write \(\mathcal Z=cQ^n s^a(s+f(t))^b\), with \(c\ne0\).
Use rational primes \(p\) between \(X^{1/5}\) and \(2X^{1/5}\)
splitting completely in the normal closure of \(K(\sqrt{-3})\).
By Chebotarev there are \(\gg X^{1/5}/\log X\).
At each take one place of residue field \(\F_p\). Discard
fixed bad primes and primes where a nonzero scalar in
the two expressions fails to be a unit. These cost
\(X^{o(1)}\) primes by their heights. All nonzero exponents
and their nonzero sums occurring below have absolute value
less than \(p\) for large \(X\).

If \(n\ne0\), fix any \(s\ne0,-f(t)\) modulo \(p\).
As a function of \(Q\), \(\mathcal Z-1\) has simple
zeros away from zero and infinity over the algebraic closure.
The factor \(\mathcal X\) has neither zeros nor poles there.
If \(n=0\), vary \(s\) for each \(Q\ne0\). As a function
of \(s\), \(\mathcal Z\) has zeros and poles only in
\(\{0,-f(t),\infty\}\). If the entire inverse image of one
is also in this set, its degree is one by Riemann--Hurwitz
applied to the three fibres. The degree is determined by
\(a,b,-a-b\) and is unchanged on reduction. When it is
one the remaining endpoint must map to one. Unless that
identity holds in \(K\), discard the primes where it holds
on reduction, again at cost \(X^{o(1)}\) by the height
of the difference from one. Thus outside the stated
alternative there is a zero of \(\mathcal Z-1\) off
the three endpoints. Its multiplicity is one or two
since the logarithmic derivative is
\[
                     \frac a s+\frac b{s+f(t)}
\]
with nonzero numerator of degree at most one over the
common denominator. Here too \(\mathcal X\) is a unit
at that zero.

In either case the function in \eqref{eq:power88} has
a zero of multiplicity prime to three. The smooth
projective model of its cube root is geometrically
integral of genus \(X^{o(1)}\), by tame Riemann--Hurwitz
since the degree of the function is \(X^{o(1)}\).
By Hasse--Weil it has at most \(p+1+X^{o(1)}\sqrt p\)
points. Since \(p\equiv1\bmod3\), each nonzero cube
value contributes three points. Indeed off the zeros and
poles the cover is finite \'etale and hence already normal.
Including zeros, poles
and exceptional endpoints among the allowed residues
still leaves at most half of all residue pairs for large
\(X\). A global cube reduces to a cube whenever the
expression is defined with nonzero reduction.

In the \(2d\) integral basis coordinates reduction to each
residue pair is surjective with equal fibres. For a box of
side comparable with \(X\) containing the original region,
let \(I_p\) indicate a forbidden residue and \(\mu_p\ge1/2\)
its proportion modulo \(p\). Average over integer points
in the box. For \(p\ne p'\), the Chinese remainder theorem
and counting residue classes in intervals give
\[
  \mathbb E (I_p-\mu_p)(I_{p'}-\mu_{p'})
                           =O_d(pp'/X).
\]
With \(J\) usable primes the second moment of the sum
of the centred indicators is \(O(J+J^2 X^{-3/5})\).
On a surviving tuple the absolute sum is at least \(J/2\).
This proves the bound, including the union over all
\(X^{o(1)}\) expressions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cubic88}]
First let \(\mathcal Z\) be constant. Unique factorisation
forces all three new exponents to vanish, so \(z'\) is
an old unit. For each such choice, discard tuples for which
a new prime divides \(z'-1\). Only \(X^{o(1)}\) rational
primes can occur, by the height bound. Equality of a form
norm to a fixed prime costs \(O(X^{2d-1})\) by the grid
bound. Over all choices this loss is negligible.
Now the sum in \eqref{eq:mass88} for the enlarged support
equals the corresponding sum for the old one. The fixed
bound for \(T\) therefore applies, even if the proposed
argument has new denominators. Both \(z'\) and \(t'\)
belong to a fixed finite list, hence so do the witnesses.
For sufficiently large new primes all such solutions are old.

In the nonconstant case apply Lemma~\ref{lem:sievecubic88}.
The six fractional linear functions are the six permutations
of \(0,1,\infty\) acting on \(z_0\).
At a place over \(q\) we have \(x_0,x'\equiv1\) and
\(z_0,z'\equiv1\). Only \(z_0\) and \(1/z_0\) remain.
The reciprocal gives
\[
             f(t')/f(t)=-x'/(x_0 z_0)\equiv-1\bmod q,
\]
a contradiction. Hence \(z'=z_0\) and
\(\lambda=x'/x_0=f(t')/f(t)\) is a \(T'\)-unit.
Both distances have no positive orders on \(T'\), so
their positive divisors coincide. In particular
\(M(t')=M(t)\). Outside \(T'\) both \(x'-1\) and \(x_0-1\)
are divisible by that common divisor to power \(b_0\).
If \(\lambda\ne1\), since \(x_0\) is a unit,
\[
 b_0 M(t)\le h(\lambda-1)
       \le h(f(t'))+h(f(t))+\log2
       \le 2C_1 M(t)+\log2 .
\]
We take \(b_0>2C_1+14\) as well as the initial requirement.
This contradiction proves \(\lambda=1\), giving \(t'=t\)
by injectivity and then \(x'=x_0\). The solution is unique
among the new ones, and is new because \(A/Q\) has a pole
at the prime of \(Q\).

The search can check complete lists over each finite
support by \eqref{eq:mass88}. Apply the schedule of
Theorem~\ref{th:units88} with \(k=2\) alone. The same
pairing, prime restrictions, sparsity, proper-subfield
intersection and count argument apply. At a fixed argument,
\(x/f(t)\) identifies the fibre with the affine line
minus \(0,-1\), as \(f(t)\ne0\). This proves the geometric
assertions as well.
\end{proof}

\begin{example}\label{ex:sieve88}
For a small instance of the exceptional permutation, take
\(s=3\), \(f=5\) and a place over five. Then
\(z_0=8/3\equiv1\bmod5\), and
\((1/z_0-1)/(z_0-1)=-3/8\equiv-1\bmod5\).
For the multiplicity check take the rational function
\(-4s(s+5)/25\). Its difference from one is
\(-(2s+5)^2/25\). The double zero at \(-5/2\) suffices
for the cubic cover to be geometrically integral, although
it would give no such argument for a square root.
For \(p=103\), the same rational function minus one
takes cube values or meets one of the two finite omitted
endpoints at just \(35\) of the \(103\) residues.
The exact counts for eight primes appear in
\path{verification88/cubic88.py}.
\end{example}

This method needs neither an effective linear \(abc\)
inequality nor a rank hypothesis. One infinite support works
simultaneously for every program and arity. For inputs
from a proper subfield, a solution contained in that
subfield would already occur on the empty support, which
the choice of \(b_0\) excludes. Thus even this reduction of
the degree does not descend to ordinary integer witnesses.

\subsection{Why degree three is necessary for finite counts}

We give a short argument for prime ideals individually,
including sets that are not stable under conjugation.
For higher ranks one can use binary planes through a given
point instead of an approximation theorem for integral points.

\begin{theorem}\label{th:optimal88}
Let \(K\) be a number field. Given a polynomial over \(K\)
of degree at most two in any positive number of variables,
one can compute a finite list of \(K\)-points containing
every solution over \(B_S\) whenever that solution set is
finite. The list is independent of the set of prime ideals
\(S\). If \(S\) is recursive, the exact finite set is thus
computable under the finiteness promise.
\end{theorem}

\begin{proof}
Complete squares and clear denominators to obtain affine
coordinates \(y=Dx+t\) with \(D,t\) integral over
\(\mathcal O_K\), \(\det D\ne0\), and equation
\[
         q(y_1,\ldots,y_r)+\sum_{j>r}\lambda_j y_j=c,
           \qquad q=\sum_{i=1}^r a_i y_i^2
\]
with integral coefficients and \(a_i\ne0\). There is a
nonzero integer \(m\) with \(mD^{-1}\) integral. A change
of \(y\) by a vector in \(m B_S^n\) therefore preserves
the allowed coset. A linear equation has either an easily
listed unique root in one variable, no point, or infinitely
many points by translation. For \(r>0\), if some
\(\lambda_j\ne0\), vary \(y_1\) by multiples of
\(m\lambda_j\) and compensate with \(y_j\). If all
\(\lambda_j=0\) and \(r<n\), vary a free coordinate.
Thus only full rank remains. In rank one list both possible
roots. If \(c=0\) list just the origin in the new coordinates,
since scaling a nonzero solution by integers one modulo \(m\)
would give infinitely many.

Suppose \(n=r\ge2,\ c\ne0\) and a point \(y\) exists.
If \(q\) is isotropic at some archimedean or inverted
place \(v\), there is a vector in \(y^\perp(K_v)\)
of norm \(-c\). Indeed choose a local isotropic vector
not orthogonal to \(y\) and scale it so its projection
onto \(K_v y\) is \(y\), then subtract \(y\).
Such a choice is possible because isotropic vectors span a
nondegenerate isotropic space. To see this split a hyperbolic
plane, and add a vector from that plane of the required norm
to each vector in its orthogonal complement.
By density choose \(w\in y^\perp(K)\) with \(q(w)\ne0\)
and \(-q(w)/c\) a square at \(v\). The binary plane
through \(y,w\) has form \(c\) times the norm on
\[
                 E=K[T]/(T^2+q(w)/c)
\]
and this algebra splits at \(v\).

When \(E\) is a field, its ring of integers localised
above \(S\) has a norm-one unit \(\epsilon\) of infinite
order. At a split archimedean place the ordinary unit
rank increases by Dirichlet's theorem. At a split inverted
place take \(\pi/\bar\pi\), with \(\pi\) generating a
principal positive power of one of the primes over that place.
If \(E=K\times K\), use \((u,u^{-1})\) for a unit of
infinite order in \(B_S\), available if \(S\ne\varnothing\)
by the same principal-power argument, or if the unit rank
of \(K\) is positive. The orbit of \(1\in E\), corresponding
to \(y\), then supplies infinitely many allowed points.
Indeed clear the denominators of the linear identification
from a \(\Z\)-basis of \(\mathcal O_E\) by an integer
\(m'\ne0\). A positive power of \(\epsilon\) is one modulo
\(mm'\) in the localisation, since this quotient is finite.
All its powers give the required congruence.

If \(S=\varnothing\) and the unit rank of \(K\) is zero,
the split case just omitted can be handled as follows.
For \(n=2\) and split form, write it as a product of two
integral linear forms up to a nonzero scalar.
Their values are integral factors of a fixed nonzero
element, a finite effective list since the unit group is
finite. For \(n\ge3\) we can ensure \(E\) is a field.
The nondegenerate form on \(y^\perp\) has dimension at
least two. At an auxiliary odd place of good reduction
where \(c\) is a unit it represents every nonzero residue
by a nondegenerate binary subform. Require \(-q(w)/c\)
to be a nonsquare unit there while retaining the original
local condition by weak approximation. This proves the
infinite-orbit assertion in this case as well.

It remains to bound solutions when the form is anisotropic
at every archimedean and inverted place. Then \(K\) is
totally real and the form is definite at every embedding,
so \(|\sigma y_i|\le\sqrt{|\sigma(c/a_i)|}\).
Put \(a=2\prod_i a_i\).
At an inverted place with a denominator of maximum order
\(e>0\), multiply the vector by a local uniformiser to
power \(e\) to get a primitive vector. Its value has order
at least \(2e\), and its partial derivative at a unit
coordinate has order at most \(\operatorname{ord}_v(a)\).
If \(e>\operatorname{ord}_v(a)\), Hensel's lemma gives
a nonzero local zero, a contradiction. Thus \(a y_i\)
are integral everywhere. The embedding bounds give a finite
box in the integral lattice. Enumerate it, include the finite
split binary list where applicable, undo the coordinate
change and test the equation. This list uses no information
on \(S\).
\end{proof}

\begin{corollary}\label{cor:sharp88}
On the ring in Theorem~\ref{th:cubic88} the minimum witness
count for all computably enumerable predicates with finite
fibres is two and the minimum witness degree is three, even
if arbitrarily many witnesses are allowed in the degree
comparison. Both minima are attained simultaneously with
one witness tuple at a true input.
\end{corollary}
\begin{proof}
A univariate equation is decidable by factorisation.
A quadratic representation with finite fibres would decide
membership by Theorem~\ref{th:optimal88}. Apply these
observations to the halting set on integer inputs and
use Theorem~\ref{th:cubic88} for the upper bounds.
\end{proof}

\section[A cubic with all primes over the support]{Counting on a cubic after inverting every conjugate prime}
\label{sec:fields89}

The construction of Theorem~\ref{th:cubic88} inverted just
one prime above each selected rational prime. We now invert
all of them. For a Galois ground field the resulting ring
is stable under every automorphism. An integer equation
must therefore respect conjugation. We specify the number
of solutions contributed by an entire orbit, then use one
fixed algebraic constant in the input to separate its members.

\begin{theorem}\label{th:fields89}
Let \(K/\Q\) be finite Galois of degree \(d\), let \(h\ge1\)
and let \(w\equiv1\bmod h\) be a prime greater than three
unramified in \(K\).
Let \(E\) be the degree \(h\) subfield of \(\Q(\zeta_w)\)
and put \(L=KE\). Fix a computable nondecreasing unbounded
function \(b\) on \(\mathbb N\). There is an infinite
recursive set \(S\) of rational primes with
\[
 \#(S\cap[1,X])\le b(X),\qquad
 \sum_{p\in S}p^{-\epsilon}<\infty\quad(\epsilon>0).
\]
All its primes split completely in \(K\) and are inert
in \(E\). Write \(A_F=\mathcal O_F[S^{-1}]\).
There is an integer polynomial \(P(c,Z,V)\), cubic in
the witnesses and linear in \(V\), with the following
properties.
\begin{enumerate}
\item For every program \(i\) and arity \(r\ge1\) there
is a polynomial \(J_{i,r}\) over \(\mathcal O_K\) so that,
simultaneously on every ring \(A_K\subseteq B\subseteq A_L\)
and every \(\mathbf t\in B^r\),
\[
 \#\{(Z,V)\in B^2:P(J_{i,r}(\mathbf t),Z,V)=0\}
   =
 \begin{cases}
    \# W_i(\mathbf t)&\mathbf t\in A_K^r,\\
    0&\text{otherwise}.
 \end{cases}
\]
All witnesses belong to \(A_K\). In particular \(A_K\)
is defined inside every such \(B\) with unique witnesses.
\item For integer coefficients throughout, there are
integer input polynomials giving instead, on \(A_K^r\),
\[
            \sum_{\sigma\in\operatorname{Gal}(K/\Q)}
                             \#W_i(\sigma\mathbf t)
\]
and again zero outside \(A_K^r\). Every invariant computably
enumerable predicate on \(A_K^r\) thus admits an integer
definition. One may prescribe exactly the size of the
stabiliser as the count at each affirmative input.
\end{enumerate}
Here the programs enumerate natural numbers on algebraic
tuples in an integral basis, and we count distinct outputs.
Every fibre at \(c\in A_L\) is the affine line minus
two distinct rational points over \(L\). The polynomials
are effective and independent of \(b\).
\end{theorem}

In particular \(h=1\) gives the cubic result on a ring
with a rational support, stable under all conjugations.
For \(K=\Q\), no algebraic constant is needed at any \(h\).
The rings then range from the rational localisation up to
the full localisation of the cyclic field \(E\).

\subsection{Keeping the height bound at higher residue degree}

Since \(w\) is totally ramified in the cyclotomic field,
\(E\cap K=\Q\) and \([L:K]=h\).
We use the prime patterns of Section~\ref{sec:cubic88}
over \(K\), but all height bounds and finite lists of
solutions will be taken over \(L\). Put \(n=dh\).
Choose a prime \(l>\max(3,n+1)\) different from \(w\)
and unramified in \(L\). Use an outer exponent which is
a sufficiently high power of \(l\) in
Theorem~\ref{th:cyclopair87}, with bound \(n\).
Instead of the quadratic factors there is now a cyclotomic
polynomial at each scale
\[
 G(X)=\prod_{j=1}^{n+1}\Phi_l(jX),\quad
 g(t)=G(1+qt),\quad f(t)=\Delta g(t)^{3D}.
\]
Choose an unramified rational prime \(q\ge5\) outside
the prime divisors of \(6lwG(1)G'(1)\), possible since
the factors have positive coefficients and \(G\) is
nonconstant. Take
\[
   \Delta=2^{a+1}3lqw,\qquad
   D\ \text{a positive even multiple of}\
                         \#(\mathcal O_K/\Delta\mathcal O_K)^\times .
\]
Take \(a\) as large as needed for the pairing, for the
height estimate below, and at least \(2+\nu_2(n)\).

For the prime generators in \(\mathcal O_K\) prescribe
a unit class \(\gamma\) modulo \(\Delta\), equal to five at
\(2^{a+1}\), one at \(3q\) and a rational primitive root
at \(l\). At \(w\) require its norm to be primitive in
\(\F_w^\times\), possible since the residue algebra is a
product of finite fields. If a generator has positive norm
a rational prime \(p\), omit ramified primes and those
below a fixed cutoff exceeding \(n+1+\Delta\).
Then \(p\) splits completely in \(K\) by normality and is
inert in \(E\) by its residue at \(w\). Each prime over
\(p\) in \(K\) therefore has exactly one extension to
\(L\), unramified of relative degree \(h\).
We have
\[
                  \nu_2(p^h-1)=2+\nu_2(n),
               \qquad p^h\not\equiv0,1\bmod l ,
\]
by comparing \(p^h\) with \(5^n\) at two and with the
\(n\)-th power of a primitive root at \(l\). These are
the conditions for pairing in \(A_L\).

The only possible roots of \(\Phi_l\) are primitive
\(l\)-th roots of unity, absent from \(L\) and from
every residue field of size \(p^h\) above \(S\).
Consequently every factor of \(g(t)\) has order
\((l-1)\min(0,\operatorname{ord}_{\mathfrak p}(1+qt))\)
there. At each complex embedding all but at most one factor
satisfy
\[
           |\Phi_l(jz)|\ge c_0\max(1,|z|)^{l-1},
                   \qquad z=\sigma(1+qt),
\]
for an effective \(0<c_0\le1\). Indeed the root circles
have distinct radii \(1/j\). Outside a fixed disc use the
leading coefficients, and inside it take the positive
minimum over pairs of the maximum of the two normalised
absolute values. This minimum is effective by real algebraic
comparison. One index works at every embedding. Thus with
\(M(t)=n^{-1}\log N^+(f(t))\) computed in \(L\),
the product formula as in \eqref{eq:heightunits88} gives
\[
 M(t)\ge\log\Delta+
   3D\max\{0,\log c_0+(l-1)h_{\rm abs}(1+qt)\}.
\]
Here \(h_{\rm abs}\) denotes the absolute logarithmic height,
to distinguish it from the relative degree. Increasing \(a\)
before choosing \(D\) ensures
\(M(t)\ge1+6h_{\rm abs}(t)\), for instance by the same
bound on \(\log\Delta\) as in Section~\ref{sec:cubic88}.
Hence \(h_{\rm abs}(f(t))\le C_1 M(t)\) effectively.
At all places above \(q\), \(g(t)\equiv G(1)\) is a unit
and its divided difference in \(1+qt\) is a unit by
\(G'(1)\). Exactly as there, \(f\) is injective on \(A_L\)
and \(f(t')/f(t)\equiv1\bmod q\) there locally.

Use \eqref{eq:cubic88} in its original form
\[
 x=1+f(t)^{b_0}(1+qZ),\qquad y=x+f(t),\qquad
                      P(t,Z,V)=Vxy-1.
\]
All hypotheses of the height argument
\eqref{eq:large88}--\eqref{eq:mass88} and
Lemma~\ref{lem:ratio88} now hold in \(L\), taking as
inverted places the full set over each rational prime.
In particular for \(b_0>2C_1+14\) the quotient \(z=y/x\)
has height exceeding \(10M(t)\). Increase \(b_0\) to
exclude the entire empty-support list in \(L\).
The joint lists of inputs and witnesses over finite supports
are effective, and on any fixed number of primes of norms
\(O(X^{O(1)})\) the logarithmic heights of \(x,y,z,t\)
are at most \(X^{o(1)}\).

\subsection{Separating the conjugate prime generators}

Suppose the current rational support is \(T\) and a new
solution is required at \(t\in\mathcal O_K[T^{-1}]\).
In the search retain a totally positive generator for
each selected prime of \(K\), meaning positive at every
real embedding. When one generator is chosen include all
of its conjugates. Write \(f(t)=a_0/d_0\) as in
Section~\ref{sec:cubic88}, using these generators to clear
the denominator. The denominator orders are multiples
of \(3D\), so \(d_0\equiv1\bmod\Delta\). Since \(D\) is even,
both coefficients are positive at real places.

Use the three forms \(Q,A,d_0 A+a_0Q\) of
\eqref{eq:triple88} over \(\mathcal O_K\), with
the same congruences there, and require their values to
be prime generators of class \(\gamma\).
The local checks for \eqref{eq:triple88} use only that
\(a_0\equiv0,\ d_0\equiv1\bmod\Delta\), coprimality,
and that the extra prescribed primes away from \(T\)
divide \(a_0\). Thus the check includes the new prime \(w\).
The count from Kai's theorem~\cite[Theorem~12.1 and
Remark~12.3]{Kai88} as applied in \eqref{eq:countprimes88}
is \(\gg X^{2d}/(\log X)^3\) in a fixed dilated box with
distinct rational prime norms comparable to \(X^d\).
At complex places the third form cannot vanish at the centre
\(Q=1,A=2\), since \(f(t)\ne-2\) by its order at \(q\).

Let \(T'\) adjoin these three rational primes.
Over \(L\) each new prime ideal is generated by exactly
one of the \(3d\) displayed values and their conjugates.
Indeed the \(d\) conjugates give distinct primes of \(K\)
because the rational prime splits completely, and each
stays prime in \(L\). There is an intended solution with
\[
           x_0=A/Q,\qquad z_0=1+f(t)Q/A
\]
and also every conjugate of this solution.
We show that, outside a negligible subset of prime tuples,
these are exactly the new solutions in
\(\mathcal O_L[(T')^{-1}]\), even with the argument allowed
to vary in that ring.

For each \(\sigma\in G_K:=\operatorname{Gal}(K/\Q)\)
consider the variables
\(Q_\sigma=\sigma Q,\ A_\sigma=\sigma A\) and
\(s_\sigma=A_\sigma/Q_\sigma\).
In an integral basis of \(K\) these \(2d\) variables
\(Q_\sigma,A_\sigma\) are independent linear coordinates
over \(L\) by separability. Write \(f_\sigma=\sigma f(t)\).
As in Lemma~\ref{lem:sievecubic88}, the possible first units
and quotients \(x',z'\) are specialisations of
\(X^{o(1)}\) pairs \(\mathcal X,\mathcal Z\) of expressions.
Each expression is a product of integer powers of these
\(3d\) forms times an old unit in \(L\).
This uses the height bound just proved, the bounded heights
\(O(\log X)\) of the generators, and the lattice of old
units. In particular
\[
 \mathcal Z=c\prod_{\sigma\in G_K}
       Q_\sigma^{n_\sigma}s_\sigma^{a_\sigma}
                         (s_\sigma+f_\sigma)^{b_\sigma}.
\]
All absolute exponents and the height of the nonzero
scalar \(c\in L\) are \(X^{o(1)}\).
We still require \(\mathcal X(\mathcal Z-1)/\Delta\)
to specialise to a cube, this time over \(L\).

\begin{lemma}\label{lem:conjugates89}
Apart from \(O(X^{2d-1/5+o(1)})\) integral tuples in total,
a nonconstant \(\mathcal Z\) passing this cube test must
be a fractional linear function of a single \(s_\sigma\)
mapping \(0,-f_\sigma,\infty\) bijectively to
\(0,1,\infty\).
\end{lemma}
\begin{proof}
Use the sieve of Lemma~\ref{lem:sievecubic88} with auxiliary
primes splitting completely in the normal closure of
\(L(\sqrt{-3})\), discarding also divisors of the determinant
of the embedding matrix. At one chosen place over each such
prime \(p\) all \(2d\) coordinates reduce independently
and uniformly as the integral basis coordinates run over
\(\F_p^{2d}\). Discard the same bad scalar reductions as in
that proof. In counting allowed residues we may include all
zeros of the \(3d\) forms at cost \(O_d(1/p)\) in proportion.
On the complement we can use \(Q_\sigma,s_\sigma\) as
coordinates.

If some \(n_\sigma\ne0\), vary just \(Q_\sigma\).
The zeros of \(\mathcal Z-1\) away from zero and infinity
are simple and \(\mathcal X\) is a unit there. Otherwise
vary one \(s_\sigma\) whose factor is nonconstant.
If its degree is at least two, the three-fibre argument
and logarithmic derivative in Lemma~\ref{lem:sievecubic88}
give a zero of multiplicity one or two off the three
endpoints for every fixed choice of the other coordinates.
The exponents are smaller than \(p\) in absolute value and
the same is true for all their relevant sums.

If the degree is one, the remaining endpoint, other than
the zero and pole, must map to one to evade this argument.
With only one nonconstant factor this is the same scalar
condition as in that lemma, at cost \(X^{o(1)}\) more
excluded primes unless the asserted identity holds.
With another nonconstant factor it is a nontrivial
equation in the other coordinates. More explicitly, fix
all but one other nonconstant \(s_\tau\). Its monomial
\(s_\tau^{a_\tau}(s_\tau+f_\tau)^{b_\tau}\) must have a
specified nonzero value. This excludes from the argument
a proportion at most \(X^{o(1)}/p\) of all choices.
Here the endpoint value was taken for the fractional
linear function after cancellation, so it is finite and
nonzero.

On every remaining slice the cube-root cover is geometrically
integral and its genus is \(X^{o(1)}\) as in the cited lemma.
Off the zeros and poles each nonzero cube value has three
rational preimages, since \(p\equiv1\bmod3\).
The allowed proportion is thus at most
\(1/3+X^{o(1)}p^{-1/2}<1/2\) for large \(X\), including the
exceptional coordinates. The same second moment on the
\(2d\) integral basis coordinates proves the result.
\end{proof}

Suppose first that \(\mathcal Z\) is constant. Its expression
uses no new primes, by unique factorisation in the independent
coordinates. As in the proof of Theorem~\ref{th:cubic88},
exclude prime tuples for which one of the new rational primes
lies under a divisor of \(z'-1\) of positive order.
There are only \(X^{o(1)}\) such rational primes over all
the constant expressions with \(z'\ne1\), by their heights.
Each norm equality costs \(O(X^{2d-1})\) points.
Now the old logarithmic bound in \eqref{eq:mass88} applies
to the old unit \(z'\) over \(L\). Only a fixed finite list
of solutions is possible and none requires new primes for
large \(X\).

In the other case the six functions of the lemma act by
permutations of \(0,1,\infty\) on \(\sigma z_0\).
At every place above \(q\), \(z'\) and \(\sigma z_0\) are
one modulo \(q\). The only possibilities are \(\sigma z_0\)
and its reciprocal. The reciprocal would give
\[
 f(t')/f(\sigma t)=-x'/\big((\sigma x_0)(\sigma z_0)\big)
                                      \equiv-1\bmod q ,
\]
contradicting the congruence for ratios of \(f\).
Thus \(\lambda=x'/(\sigma x_0)=f(t')/f(\sigma t)\)
is a unit. Both distances have no positive orders over \(T'\),
so their positive divisors agree, and \(M(t')=M(\sigma t)\).
If \(\lambda\ne1\), divisibility of \(x'-1\) and
\(\sigma x_0-1\) outside the support gives
\[
 b_0 M(\sigma t)\le h_{\rm abs}(\lambda-1)
             \le 2C_1 M(\sigma t)+\log 2,
\]
an impossibility. Injectivity yields \(t'=\sigma t\), and
the witnesses are uniquely determined by \(x'=\sigma x_0\)
and \(t'\). This proves the assertion about new solutions.
There are exactly \(d\) distinct triples of argument and
witnesses, because the denominator prime of \(A/Q\) has
\(d\) distinct conjugates. None is old.

\subsection{Counting the orbit}

\begin{proof}[Completion of the proof of Theorem~\ref{th:fields89}]
Use fixed binary trees of the pairing polynomial on \(A_L\)
from Theorem~\ref{th:cyclopair87}. Tag the result by pairing
it with an ordinary nonnegative integer encoding the program,
the arity and a bit. On the first choice of bit include a
fixed integral primitive element \(\theta\) of \(K\) in
the tree before the input tuple. On the second use just
the input tuple. In the latter case the whole polynomial
has integer coefficients.

Over the current localisation of \(K\) enumerate the requests
for both tags exactly as in Theorem~\ref{th:units88}, one
per distinct output at each tuple. For a request take the
corresponding code as \(t\). Adjoin the three rational
primes of one successful block. The finite comparison in
the search is over the old and new localisations of \(L\)
and requires the exact change just proved, including every
conjugate. The negligible losses are smaller than the prime
count. This proves termination of each search. Use the
cutoffs of that theorem with the current total number of
rational primes, giving the same recursiveness and sparsity.
No solution occurs initially and every eventual solution
occurs at a finite stage. There are infinitely many requests.

Every contribution to the count at a code equals the
\(\sigma\)-conjugate of the solution added for one request,
for a unique \(\sigma\in G_K\) for that request.
The integer pairing commutes with field embeddings.
At the first tag, injectivity forces
\(\sigma\theta=\theta\), hence \(\sigma=1\), and then
identifies the input exactly. At the second tag it identifies
the queried input with the conjugate of the source tuple.
For each \(\sigma\) the number of contributions is therefore
the number of outputs at the inverse conjugate. This proves
both counts and shows that inputs outside \(A_K^r\) cannot
contribute, even when searching in \(A_L\).
All solutions lie in \(A_K\), so the intermediate rings give
the same results. For an invariant predicate let its program
print zero just on accepted tuples that are least in their
finite orbit under a fixed computable order. The sum then
counts exactly the stabiliser at an accepted tuple.
Finally \(x/f(t)\) identifies the fibre over any \(t\in A_L\)
with the affine line minus \(0,-1\).
\end{proof}

\begin{corollary}\label{cor:fields89}
For every \(K,E,L\) as in Theorem~\ref{th:fields89},
all computably enumerable predicates on tuples from \(A_L\)
have single-fold definitions with \(h+1\) witnesses and
coefficients in \(\mathcal O_L\). The same number suffices
to represent the number of distinct outputs of any program.
In particular \(h=2\) and \(h=3\) give three and four
witnesses respectively, independently of the degree of \(K\).
\end{corollary}
\begin{proof}
The fields \(K,E\) have coprime discriminants, so an integral
basis \(1,\omega_2,\ldots,\omega_h\) of \(E\) is an integral
relative basis of \(L/K\). Indeed at every rational prime
at least one integer algebra is finite \'etale after
localisation. The tensor product is then finite \'etale over
a normal ring and hence normal, with fraction field \(L\).
Invert \(S\). Pair the input tuple over \(A_L\) into a single
element \(c\) using the same pairing as above. Introduce
\(h-1\) witnesses \(v_2,\ldots,v_h\), and pass
\[
                c-\sum_{j=2}^h\omega_j v_j,\quad
                          v_2,\ldots,v_h
\]
as the arguments in part (i). Since every argument must
belong to \(A_K\), these are exactly the unique relative
coordinates. The program reconstructs \(c\), finds the
tuple by enumerating \(A_L\) and runs the original program.
The search succeeds on all supplied codes. The argument
also preserves counts for finite systems by printing
distinct codes for distinct solutions.
\end{proof}

For example take \(K=\Q(\mathrm i)\), \(w=7\), and the
cyclic cubic subfield \(E\) of \(\Q(\zeta_7)\).
The rational prime \(17\) splits in \(K\) and is inert in
\(E\), since its residue three modulo seven generates the
multiplicative group. It illustrates the decomposition,
without satisfying the large cutoff. The cubic in
Theorem~\ref{th:fields89} gives single-fold definitions over
the localised Gaussian integers using their coefficients.
Passing to the larger ring in that theorem adds no witnesses
to these definitions. The corollary concerns new inputs
from the larger ring itself. Neither assertion supplies
ordinary integer witnesses or a positive-density support.

The script \path{verification89/fields89.py} checks the
residue-degree conditions of the example at a small set of
parameters. For the mixed product of two fractional linear
factors it obtains \(37631\) cube values among \(112225\)
nonexceptional pairs over \(\F_{337}\), and \(58801\) among
\(175561\) over \(\F_{421}\). In these two counts zero is
included. On a conjugation-stable list of \(81\) inputs it
checks both the stabiliser multiplicity and the separation by
a fixed primitive element. These tests do not construct the
infinite support.

\section{Quadratic equations and Frobenius classes}
\label{sec:units89}

The finite-fibre hypothesis of Corollary~\ref{cor:sharp88}
can be dropped by choosing the support more carefully.
We first describe the arithmetic questions that suffice for
quadratic equations on an arbitrary infinite recursive support.
We then use this reduction to preserve the counts in
Theorem~\ref{th:fields89}.

\begin{definition}\label{def:rank89}
Fix \(K\) and an infinite recursive set \(S\) of its prime
ideals. Write \(Q_r(B_S)\) for solubility of one polynomial
over \(\mathcal O_K\) of degree at most two in any finite
number of unknowns in \(B_S\), with quadratic part of
rank \(r\) over \(K\). Denote their union by \(Q(B_S)\).
The coefficients may equivalently lie in \(K\), by clearing
denominators. For \(a\in K^\times\) let
\[
 \mathcal N_S(a)\quad\Longleftrightarrow\quad
       a\notin K_v^{\times 2}\text{ for some }v\in S .
\]
For a finite Galois extension \(E/K\) and a conjugacy class
\(C\), let \(\Phi_S(E,C)\) ask whether some \(v\in S\)
unramified in \(E\) has arithmetic Frobenius in \(C\).
A positive truth table is a computable finite expression in
the answers to queries, using only conjunction, disjunction
and the two truth constants.
\end{definition}

\subsection{Quadratic equations by rank}

We give details of the reduction because the primes inverted
here need not include all the places above a rational prime.
We use the local and global representation theorems of
Colliot-Th\'el\`ene and Xu~\cite{CTX}, the quaternion norm
and approximation theorems in~\cite{Voight}, and ray class
reciprocity~\cite{MilneCFT}. All fields are given by exact
arithmetic in finite bases. The finite computations below
can use ordinary algorithms for ideals, units and class groups.
For clarity, a ray group can be computed from a class group,
unit residues and signs. A required ray field can also be
found by enumeration. Enumerate abelian extensions of the
computed ray group order and test that their conductors
divide the modulus by the local ramification groups and the
real places. The existence and uniqueness theorems of class
field theory identify the result. To compute an Artin map,
factor coprime ideal representatives and compute Frobenius.

\begin{proposition}\label{prop:quad89}
Uniformly for \(S\) as above, the ranks other than two and
three are jointly decidable. Rank three reduces to at most
one positive query to \(\mathcal N_S\). Rank two reduces by
a positive truth table to \(\Phi_S\), with the tests for
primes in a specified finite set made directly using \(S\).
\end{proposition}

\begin{proof}
Use the change \(y=Dx+t\) from Theorem~\ref{th:optimal88}.
Describe the image of \(B_S^n\) inside \(B_S^n\) by
enumerating its residues modulo \(m B_S\), where \(mD^{-1}\)
is integral. This is exact because adding \(m B_S^n\)
preserves the image. The quotient is the product of the
finite local quotients at \(v\mid m,\ v\notin S\).
Work with one resulting coset at a time. If a radical
variable has a nonzero linear coefficient \(\lambda\),
test the equation modulo \(m\lambda B_S\). Correct the
error by changing that variable by a multiple of \(m\).
Otherwise discard the free coordinates. Constants and
one-variable equations are decidable directly. We are left with
\begin{equation}\label{eq:ball89}
  q(y)=c,\qquad y\in a+m B_S^r,\qquad
  q(y)=\sum_{i=1}^r A_i y_i^2,\qquad A_i\ne0 ,
\end{equation}
where \(a\) is integral and all coefficients are integral.

For \(c=0\) test the origin. A split binary cone gives two
lines, handled by linear algebra over \(K\) and congruences
in fractional ideals. In detail, on a line \(y=t u\) the
allowed \(t\)'s are intersections of translates of fractional
ideals at the noninverted places. Only finitely many places
differ from the integral condition, and the Chinese remainder
theorem in a fractional ideal suffices. For \(r\ge3\) test
isotropy by Hasse--Minkowski. In the isotropic case weak
approximation on the nonzero cone follows from the dense
chart \(uv=q'(w)\), \(u\ne0\), obtained by splitting a
hyperbolic plane. This chart is dense at smooth local points
by local parameters. At a place admitting zero in the coset
one may scale down a nonzero isotropic vector. Approximate
at the finitely many noninverted places dividing \(m\),
then multiply by an algebraic integer congruent to one
there to the required precision and clearing the remaining
denominators elsewhere. The ideals involved are coprime.

For \(c\ne0,\ r\ge3\) test existence over \(K\) by applying
Hasse--Minkowski to \(q\perp\langle-c\rangle\), using a
hyperbolic chart to avoid a zero last coordinate. Find a
point \(e\) by enumeration. At noninverted finite places
require the local integral coset in \eqref{eq:ball89}.
Only primes of \(m\) or poles of \(e\) can cause a failure.
A failed local test is detected at finite precision by
compactness. At any smooth solution one partial derivative
has finite valuation \(t_0\), so an approximate zero to
valuation greater than \(2t_0+h\) certifies a lift retaining
precision \(h\). This also handles the preceding cone test
on a coset excluding zero.

In rank at least four take a good odd \(v_0\in S\), where
\(q\) is isotropic by reduction and lifting. Multiply \(e\)
by \(\delta\in\mathcal O_K\) supported on \(S\) to clear
its poles there, taking generators of principal powers of
the finitely many necessary prime ideals. For the target
\(\delta^2 c\) use \(\delta e\) at inverted places and
multiply the given local points by \(\delta\) elsewhere.
Theorem 6.1 of~\cite{CTX}, for representation of the unary
form with that coefficient, gives a point integral away
from \(v_0\), approximating the specified points at all
noninverted divisors of \(m\). Divide by \(\delta\).

\subsubsection*{The one sign in rank three}
Write \(q=\langle A,B,C\rangle\) and \(a_*=-ABCc\).
In the quaternion algebra \(\mathcal D=(-BC,-AC)_K\)
send \(y\) to \(w=Ay_1 i+By_2 j+y_3ij\). Then
\(\operatorname{nrd}(w)=ABCq(y)\) and \(w^2=a_*\).
Use \(e\) also for the reference quaternion. An invertible
conjugator taking \(e\) to \(w\) is \(e+w\) when its norm
is nonzero. Otherwise take \((e-w)u\) for an invertible
pure quaternion \(u\) perpendicular to \(e\).
Indeed \(ue=-eu\) and the two norms of \(e\pm w\) sum to
\(4\operatorname{nrd}(e)\). The centraliser is the quadratic
\'etale algebra generated by \(e\). Consequently
\[
         \epsilon_v(w)=(\operatorname{nrd}(\alpha),a_*)_v,
               \qquad w=\alpha e\alpha^{-1},
\]
is independent of the conjugator and classifies the orbits
of \(\operatorname{SL}_1(\mathcal D)(K_v)\). Equality of
signs says precisely that a centraliser norm corrects the
quotient of the two conjugator norms.

Take a finite set \(W\) containing the dyadic places, poles
of \(e\) and divisors of \(ABCcm\). Outside \(W\) each
integral point has sign \(+1\). One of \(e\pm w\) has unit
norm and the perpendicular lattice to \(e\) is unimodular,
so \(u\) may have unit norm in the sense of valuation zero.
Two units have trivial Hilbert symbol at an odd place.
On the admitted local points at \(v\in W\setminus S\)
compute the possible signs by subdividing residue balls.
The conjugator formulas with nonzero norm give open sets
of constant sign after sufficiently fine subdivision, since
units congruent to one to precision \(>2v(2)\) are squares.
Use a Hensel certificate within such a ball or discard
nonsolutions by congruences. Compactness gives termination,
as every solution has a neighbourhood with a certified
sign and every nonsolution has a discarded neighbourhood.

If these local sets are nonempty, a global point exists
exactly when at least one of the following holds.
\begin{enumerate}
\item The finite sets allow a product of signs equal to \(+1\).
\item \(\mathcal N_S(a_*)\) holds.
\item Some real place splits \(\mathcal D\) and has \(a_*<0\).
\end{enumerate}
Necessity follows by reciprocity applied to a global
conjugator. For sufficiency, correct a negative product
at a single place in the second or third case. The reduced
norm is onto at finite places and split real places. Use
positive reduced norms at real division places. Prescribe
all remaining signs as positive.

Here are details ensuring that no class group condition is
lost. Enlarge \(W\) by the correcting finite place if needed.
Choose \(b\in K^\times\) by weak approximation with local
square classes producing these signs on \(W\) and the chosen
signs of the norms at the real places. Let \(I\) be the
part of \((b)\) away from \(W\). Take a prime outside \(W\)
in the class of \(I\) for the narrow ray modulus supported
at \(W\) with exponents \(>2v(2)\). Such primes exist by
Chebotarev. Its quotient by \(I\) is generated by a totally
positive element locally congruent to one at this precision.
Multiply \(b\) by that generator. All unchecked symbols
are now positive except possibly at the new prime, where
reciprocity forces the same sign. The global quaternion
norm theorem~\cite[Chapter 14]{Voight} supplies a conjugator
of this norm. Its image \(e'\) of \(e\) lies in the desired
orbit at each noninverted finite place. Take a finite place in \(S\)
where \(\mathcal D\) splits and use strong approximation for the norm-one
group away from it and infinity~\cite[Chapter 28]{Voight}.
At finitely many places approximate local conjugators of
\(e'\) into the desired cosets, including all exceptional
places and poles of \(e'\) outside \(S\). Elsewhere the
integral norm-one groups preserve integrality at good places.
This is an open condition in the restricted product and gives
the required global point. All cosets for the original equation
use the same \(a_*\), so only one query is needed.

\subsubsection*{Transferring the denominators in rank two}
Let \(q=Ay_1^2+By_2^2\) and \(c\ne0\).
In the quadratic \'etale algebra \(L=K[\theta]\),
\(\theta^2=-AB\), write
\[
       z=Ay_1+\theta y_2,\qquad z\bar z=Ac .
\]
Use the maximal order of \(L\), the product order in the
split case. The image of the integral lattice is a full
sublattice. Choose a nonzero integer \(M\) so that
\(M\mathcal O_L\) lies in the image of \(m\mathcal O_K^2\).
At noninverted places the permissible \(z\)'s are integral
and form a finite list of residues modulo \(M\) there.
Include in \(W\) the divisors of \(MAc\), the ramified
places of \(L/K\), and the places ramified in the normal
closure over \(K\) of the ray field of \(L\) modulo \(M\).
In the split case use the ray field of \(K\).
Outside \(W\) there is no residue condition.

At \(v\notin W\) an inert place forces zero valuation on
\(z\). At a split place the two valuations are \(k,-k\).
They can be nonzero only at inverted places. Classify a
choice of first prime \(\mathfrak P\) above a split \(v\)
by its ray class modulo \(M\) in \(L\). For \(L=K\times K\)
use the first component and the ray class of \(v\) in \(K\).
Each class occurs at split places outside \(W\) by
Chebotarev. Indeed a ray automorphism extends to the normal
closure fixing \(L\), and a place with the resulting
Frobenius has a choice of prime giving that automorphism.
The condition on the base place is a finite union of
conjugacy classes. Thus asking whether the class occurs
over \(S\setminus W\) uses only positive Frobenius queries
with a finite exclusion. In this proposition for general
\(S\), interpret a query with finite exclusions by adjoining
a quadratic extension ramified at every excluded place.
Choose a nonsquare of odd valuation at the excluded places
by approximation, compute all additional ramified places
and check those directly for membership and the original
Frobenius condition. For the rest take the inverse image
of the desired classes in the compositum.

If \(\mathfrak P'\) has the same class as \(\mathfrak P\),
write \(\mathfrak P'/\mathfrak P=(\eta)\) with
\(\eta\equiv1\bmod M\). Multiplication by
\((\eta/\bar\eta)^k\) moves the pair \(k,-k\) to the new
place without changing the norm or any required residue.
In the split case use \((\eta^k,\eta^{-k})\).
One representative place per available class suffices.
These representatives need not themselves belong to \(S\).
Choose them effectively, distinct outside \(W\), by
enumeration, before knowing any query answers. Given any
selected subset of classes, test solubility with the finite
support consisting of their representatives and \(S\cap W\).
A solution over \(B_S\) transfers to this test for the set
of available classes. Conversely, when all selected classes
are available, transfer each pair back to a place of \(S\).
The transfers add divisors, so coincident target places
cause no difficulty.

For completeness, on a finite support \(T\) first list
the possible ideals of \(z\) off \(T\). The nonnegative
orders over each noninverted place have their residue-degree
weighted sum prescribed by \(Ac\), giving a finite list.
Test principality modulo the classes above \(T\), obtaining
a generator \(z_0\) in the localisation when possible.
All candidates are \(z_0\) times a unit of this localisation.
Unit generators follow from ordinary units and a basis
of the lattice of relations among the inverted prime
classes. The equation that the unit norm equal
\(Ac/(z_0\bar z_0)\) is a linear system in the finitely
generated \(T\)-unit group of \(K\). Coordinates in known
generators may also be found by exhaustive search after
checking membership by valuations. Simultaneously impose
the permitted residues by enumerating exponents modulo
the exponent of the finite residue unit group away from
\(T\). Solve by integer linear algebra, including torsion.
This retains the exact norm, even when \(z_0\) is a
nonunit modulo \(M\). Take the disjunction over the
successful subsets of the conjunctions asserting availability
of their members. This proves the positive reduction.
\end{proof}

\section[Uniform decisions over all number fields]{A rational support with decidable quadratics over every number field}
\label{sec:uniform89}

We combine the choice of rational primes in
Theorem~\ref{th:fields89} with the decision procedure in
Proposition~\ref{prop:quad89}. Here there are no markers.
The positive Frobenius conditions can be imposed on
rational primes, even when the cubic is constructed using
prime elements of \(K\).

\begin{theorem}\label{th:uniform89}
In Theorem~\ref{th:fields89} the same \(S\) can be required
to have the following property. For every number field \(F\)
and every order \(\mathcal A\subseteq\mathcal O_F\),
solubility of one equation of degree at most two over
\(\mathcal A[S^{-1}]\) is decidable, uniformly in \(F\),
an integral basis of the order and the equation over \(F\).
There is no bound on the number of variables.
Moreover for every intermediate field \(K\subseteq F\subseteq L\)
and every order \(\mathcal A\) in \(F\), over
\(\mathcal A[S^{-1}]\) the least degree
for undecidability is three and the least number of
unknowns is two, attained together with integer coefficients.
\end{theorem}

\begin{proof}
Write \(H_K\) for the narrow ray field of \(K\) for the
modulus in Theorem~\ref{th:fields89}, with the specified
class \(\sigma_K\) of a totally positive lift of its
\(\gamma\). Let \(N/\Q\) be the normal closure of \(H_K\).
Let \(C_0\) be the union of conjugacy classes in
\(\operatorname{Gal}(N/\Q)\) meeting the set of elements
fixing \(K\) and restricting to \(\sigma_K\) on \(H_K\).
Away from ramification, a rational prime belongs to this
condition exactly when some degree-one prime of \(K\)
above it has a generator of the prescribed class.
Indeed one may choose a place of \(N\) to realise any
conjugate of Frobenius, and \(K/\Q\) is Galois.
In particular every such rational prime splits completely
in \(K\) and is inert in \(E\), by the norm residues.
Exclude the finite ramified set of \(N\) throughout.

\subsubsection*{An auxiliary rational prime}
Fix the old finite rational support and any nonempty
conjugacy class in a finite Galois extension of \(\Q\)
containing \(N\), mapping into \(C_0\). Among the primes
of this class in \([X^d,2X^d]\) one can choose arbitrarily
large \(p\) for which adjoining all places over \(p\)
introduces no new cubic solution over the localisation of
\(L\), even with varying argument. To see this, choose for
each such \(p\) one generator \(\pi\) in \(K\) as above.
Balancing by units in the narrow ray kernel puts all of
them in a basis box of side \(O(X)\). Chebotarev thus gives
\(\gg X^d/\log X\) distinct candidates.

The new places of \(L\) are generated by the \(d\) elements
\(U_\tau=\tau\pi\), for \(\tau\in\operatorname{Gal}(K/\Q)\),
because the primes of \(K\) above \(p\) remain prime in \(L\).
The height and unit estimates of Theorem~\ref{th:fields89}
give at most \(X^{o(1)}\) pairs
\[
    \mathcal X=c_1\prod_\tau U_\tau^{a_\tau},\qquad
    \mathcal Z=c_2\prod_\tau U_\tau^{n_\tau}
\]
for \(x,z\). The \(c_i\) are old units in \(L\) of heights
\(X^{o(1)}\). If \(n_\tau\ne0\), freeze all the other
coordinates at nonzero residues and vary \(U_\tau\).
As in Lemma~\ref{lem:conjugates89}, at the split sieve
primes these conjugate coordinates are independent by
the embedding determinant. The function
\(\mathcal X(\mathcal Z-1)/\Delta\) has a simple zero
off zero and infinity, since the residue characteristic
exceeds \(|n_\tau|\). Its cube test leaves at most half
the residues for large \(X\), including coordinate zeros
and exceptional residues, by the same curve bound.
The centred second moment of Lemma~\ref{lem:sievecubic88}
in \(d\) basis coordinates bounds the exceptional generators
by \(O(X^{d-1/5+o(1)})\) in total.

When all \(n_\tau=0\), discard rational primes below positive
divisors of any \(c_2-1\ne0\). This costs \(X^{o(1)}\)
primes. The old logarithmic estimate in \eqref{eq:mass88}
now gives a fixed finite list, whose denominators can also
be avoided, as in Theorem~\ref{th:fields89}. This proves
the auxiliary assertion. Search using the effective
complete lists over the finite localisations of \(L\).

\subsubsection*{The rational Frobenius conditions}
Intersperse the original requests with the following steps.
Visit every finite Galois extension \(M/\Q\) and conjugacy
class \(C\) infinitely often. If there is an element of
\(\operatorname{Gal}(MN/\Q)\) projecting into \(C\) and
\(C_0\), adjoin one auxiliary rational prime of its class.
Use the original sparsity cutoffs on all additions.
The assertion just proved preserves the entire count in
the larger field. As before the enumeration of tuples
includes any that acquire denominators during these steps.
All prime blocks already lie over \(C_0\). Consequently
the rational primes of \(S\) unramified in \(M\) with
class \(C\) are either absent or infinite, according to
this effective compatibility test.

Now let \(F\) be arbitrary. Put \(T_F=\{v:v\mid p,\ p\in S\}\).
We can decide \(\Phi_{T_F}(D,C)\) for every finite Galois
extension \(D/F\). Take its normal closure \(M/\Q\).
Above rational primes ramified in \(M\), check the finitely
many places directly. For the other primes enumerate
\(g\in\operatorname{Gal}(M/\Q)\). Let \(j\) be the least
positive exponent with \(g^j\) fixing \(F\) pointwise.
Keep \(g\) if \(g^j|_D\in C\). Indeed for a place of \(M\)
with rational Frobenius \(g\), its residue degree over
\(\Q\) is the order of \(g\), and the decomposition group
over \(F\) is the intersection of \(\langle g\rangle\)
with \(\operatorname{Gal}(M/F)\). The place below in
\(F\) has residue degree \(j\) and its Frobenius on
\(D\) is \(g^j|_D\). All choices of a place above the
rational prime are accounted for by using every conjugate
of \(g\). Test the retained classes for compatibility as
above. In particular quadratic nonsplitting is decidable
by also checking ramified places. Proposition~\ref{prop:quad89}
applies to \(T_F\).

Finally take a positive integer \(m\) with
\(m\mathcal O_F\subseteq\mathcal A\).
The image of \(\mathcal A[S^{-1}]\) modulo
\(m\mathcal O_F[S^{-1}]\) is computable by taking
the image of the order in the finite quotient and
discarding the components over inverted primes.
The whole ring is the preimage of this finite list.
Substitute each residue tuple plus \(m\) times unrestricted
variables in \(\mathcal O_F[S^{-1}]\), preserving degree.
This proves the uniform decision assertion.

\subsubsection*{Keeping both witnesses in an order}
Make one refinement of the original prime blocks from
the beginning. Allow the program index to include a
positive integer \(m\) as an ignored part of its code.
Whenever the code \(t\) of a requested solution lies
in \(\Z\), the distance \(f=f(t)\) is a rational integer.
For each rational prime \(p\mid m\) not yet inverted
choose an ordinary integer \(Z_0\) making
\[
        x_*=1+f^{b_0}(1+qZ_0),\qquad x_*+f
\]
units at \(p\). When \(p\mid f\) both reduce to one.
Otherwise \(p\nmid 6q\) since \(6q\mid\Delta\), so
at most two forbidden residues have to be avoided.
At every prime of \(K\) above \(p\) impose the stronger
local condition
\[
             A\equiv x_*Q\bmod m q f^{b_0},\qquad Q
             \text{ a unit}.
\]
This refines the original congruence, because
\(x_*-(1+f^{b_0})=q f^{b_0} Z_0\).
Take \(Q\) in its original class there. The denominator
\(d_0\) is one and all three forms are units. At primes
of \(\Delta\) the original class of all three forms is
preserved. Thus the proof with prime tuples applies on
this finer fixed coset, and we may take all new primes
larger than the prime divisors of \(m\).
The resulting \(Z\) reduces to \(Z_0\) and \(V\) to
\((x_*(x_*+f))^{-1}\) modulo the local part of \(m\).
These residues are rational integers modulo the respective
prime powers, the same at every conjugate. Consequently
both witnesses and all their conjugates lie in
\(\Z[S^{-1}]+m A_K\), by the Chinese remainder theorem.
All auxiliary prime additions are unchanged.

For the last assertion of the theorem, use the integer
version of Theorem~\ref{th:fields89} on rational integer
inputs to a program printing zero precisely at members of
an undecidable computably enumerable set. For the given
order choose the padded program index using \(m\) with
\(m\mathcal O_F\subseteq\mathcal A\). At an integral input
its integer tag gives an integral \(t\). The only requests
contributing to this code also have this \(t\), since
an integer is fixed by every conjugation. Each affirmative
input has exactly \(d\) ordered witness pairs even over
the order localisation, since all lie in
\(\Z[S^{-1}]+m A_K\subseteq\mathcal A[S^{-1}]\).
A negative one has none even over \(A_L\). Taking just one
variable is decidable by factorisation over the field.
\end{proof}

\begin{example}\label{ex:uniform89}
Take \(K=\Q\), \(h=3,\ w=7\). The degree-three subfield of
\(\Q(\zeta_7)\) has three real embeddings. The construction
gives one rational set \(S\) for which every quadratic
equation is decidable over the localised order
\(\Z[2\sqrt{-1}][S^{-1}]\) as well as over both designated
rings. Indeed in the first ring the coefficient of
\(\sqrt{-1}\) must vanish modulo two, since two is not
inverted. Modulo \(2\Z[\sqrt{-1}]\) the four residues
\(0,1,\sqrt{-1},1+\sqrt{-1}\) reduce the order test to
the first two. In the designated cyclic cubic field
the integer inputs in the preceding proof have one
witness pair when accepted. The count on arbitrary
algebraic inputs there uses the four witnesses of
Corollary~\ref{cor:fields89}.
\end{example}

The universal quantifier over fields in this theorem
concerns the quadratic decision algorithm. The cubic
counting result uses the chosen \(K,L\). In particular
taking \(K=\Q\) still gives infinitely many inverted
primes, and does not settle the equation problem with
three or four ordinary integer unknowns.

\begin{corollary}\label{cor:chain89}
Use \(S,K,L\) from Theorem~\ref{th:uniform89}. For every
ring \(A_K\subseteq B\subseteq A_L\) put \(F=\operatorname{Frac}(B)\)
and \(r=[F:K]\). All quadratic equations over \(B\)
are decidable and the least degree and number of variables
for undecidability are three and two. Every computably
enumerable predicate on tuples of \(B\) has a single-fold
representation with \(r+1\) witnesses and coefficients in
\(B\). Exact output counts are possible as well.
\end{corollary}
\begin{proof}
The \(\Q\)-span of \(B\) is a finite-dimensional domain,
hence the field \(F\). Clear denominators on a basis from
\(B\) to see that \(\mathcal A=B\cap\mathcal O_F\) has
full rank. Since \(A_\Q\subseteq B\subseteq A_F\),
clearing just the inverted rational primes gives
\(B=\mathcal A[S^{-1}]\). This proves the decision and
minimality assertions. No algorithm for extracting
\(\mathcal A\) from an unspecified subring is required.

The group of \(L/K\) identifies with the cyclic group of
\(E/\Q\). Thus \(F=KE'\) for the degree \(r\) subfield
\(E'\) of \(E\). Use the relative integral basis
\(1,\omega_2,\ldots,\omega_r\) from the coprime
discriminant argument in Corollary~\ref{cor:fields89}.
Choose \(m\ge1\) with \(m\mathcal O_F\subseteq\mathcal A\).
Pair the input into \(c\in B\), and pass
\[
         m c-\sum_{j=2}^r(m\omega_j)v_j,\quad
                              v_2,\ldots,v_r
\]
to Theorem~\ref{th:fields89}(i). Now all coefficients are
in \(B\). The arguments must lie in \(A_K\), forcing the
unique relative coordinates of \(c\) as before since
\(A_F\cap K=A_K\). The first argument is \(m\) times
the first coordinate, so divide it by \(m\) in the program. The relative coordinates themselves
lie in \(A_K\subseteq B\). Membership in \(B\) is decidable
from the order, so the program can search the paired tuples
in \(B\) and run the original computation. The two remaining
witnesses also belong to \(A_K\), proving the count.
\end{proof}

\begin{example}\label{ex:seven89}
Take \(K=\Q,\ w=7,\ h=6\). For a single \(S\) the
quadratic subfield \(\Q(\sqrt{-7})\) and the real cubic
subfield \(\Q(\zeta_7+\zeta_7^{-1})\) of \(L=\Q(\zeta_7)\)
give respectively \(2+1=3\) and \(3+1=4\) witnesses.
This holds for every localised order in the two subfields.
For example the quadratic order with basis
\(1,1+\sqrt{-7}\) uses \(m=2\) and
\(\omega_2=(1+\sqrt{-7})/2\). The first two arguments
above for \(c=3+2\omega_2\) are \(6,2\). Indeed
\(2c-(1+\sqrt{-7})\cdot2=6\).
For integer inputs alone the two-witness cubic already
works on every ring between \(A_\Q\) and \(A_L\).
\end{example}

\section[One nonintegral coordinate]{Two prime denominators and an ordinary integer witness}
\label{sec:units90}

The prime tuple in \eqref{eq:triple88} has a denominator
prime \(Q\). Setting \(Q=1\) would ask for two primes
at a prescribed distance, even over \(\Q\). Instead we
let the distance range over a finite list of multiples
and recover the pair from a congruence. This makes the
first witness an ordinary integer on \emph{every} solution.

\begin{definition}\label{def:pair90}
Fix \(k=105\), and put
\[
  \mathcal I=\{(i,j):0\le i<j<k\},\qquad m=|\mathcal I|=5460 .
\]
For an infinite set \(S\) of rational primes write
\(R=\Z[S^{-1}]\), \(A_L=\mathcal O_L[S^{-1}]\), and
\(\mathcal D_S=\{1/(p p'):p,p'\in S,\ p<p'\}\).
A prime used in a pair will be used in no other pair
in the construction, including pairs for different inputs.
Here and below we count distinct outputs of a program.
\end{definition}

\subsection{Two simultaneous primes}

\begin{lemma}\label{lem:may90}
Let \(L_i(n)=a n+b_i\), \(0\le i<105\), be a fixed
admissible system of integer linear forms with \(a>0\)
and distinct constants. There are at least \(X^{1-o(1)}\)
integers \(n\in[X,2X]\) at which two or more of the forms
are prime.
\end{lemma}
\begin{proof}
This is the fixed-form prime cluster argument of Maynard
\cite{May73,MaySmall73}. We recall why the numerical choice
and the power saving required below are compatible.
Use \(M_{105}>4\) from Proposition 4.3(ii) of
\cite{MaySmall73}. Choose a fixed smooth sieve function
on the simplex with ratio \(\sum J^{(i)}/I>4\).
Smooth approximation suffices since integration along a
coordinate is bounded on \(L^2\) after zero extension to
the cube. Take \(R_0=X^{1/4-\eta}\) with sufficiently
small fixed \(\eta>0\).
The nonnegative weights in Propositions 4.1 and 4.2
there have sum \(X^{1+o(1)}\) and their weighted average
of the number of primes exceeds \(1+\epsilon\) for some
fixed \(\epsilon>0\).

For the change from translates to the fixed forms, the
small-prime product \(W_0\) eventually includes every
prime dividing \(a\) or any \(b_i-b_j\) with \(i\ne j\).
Choose the initial class by admissibility. Outside \(W_0\)
the roots of the forms are distinct and simple. The
divisor expansion thus has the same compatible tuples.
For the prime at \(i\) the two corresponding divisors
must equal one, and the prime count on a compatible class
modulo \(u=W_0\prod_j[d_j,e_j]\) uses a reduced class
modulo \(a u\). The length factor \(a\) cancels since
\(\varphi(a u)=a\varphi(u)\). The error estimate by
Bombieri--Vinogradov applies with \(a W_0 R_0^2\)
below \(X^{1/2-\eta}\) for large \(X\). The moduli
\(a u\) are distinct as \(u\) varies and the divisor
multiplicity bound only changes by a fixed factor. This
is also the change of variables used for fixed forms
in \cite[Theorem 3.4]{May73}.

Finally the weights are at most \(X^{o(1)}\) individually.
The sieve coefficients are bounded by a fixed power of
\(\log X\) by their divisor-sum formula, using
\(\sum_{r\le R_0}1/\varphi(r)\ll\log(2R_0)\), and the
number of relevant divisor tuples at any \(n\) is at most
\(\prod_i\tau(L_i(n))=X^{o(1)}\).
At least \(\epsilon/(k-1)\) of the weight is on integers
with two primes. This proves the count. No uniformity
in the coefficients is used.
\end{proof}

\subsection{A finite list of cubics}

Take \(L\) to be the degree \(h\) subfield of
\(\Q(\zeta_w)\), where \(w>3\) is prime and \(h\mid w-1\).
This includes \(L=\Q\). Use the data of
Theorem~\ref{th:fields89} with ground field \(\Q\),
taking \(l>\max(k,h+1)\) different from \(w\), and
\(q>2k\) distinct from \(w,l\) and avoiding
\(G(1)G'(1)\). Include every prime at most \(k\) in
\(\Delta\), once if absent. Extend the unit class by
one at these additional primes. Use a prime representative \(c\) of the resulting class, so in
particular \(c\equiv1\bmod q\) and \(c\) is primitive
modulo \(w\) and \(l\). Require all inverted primes
to be sufficiently large and congruent to \(c\bmod\Delta\).
They are inert in \(L\). The pairing polynomial of
Theorem~\ref{th:cyclopair87} is injective on \(A_L^2\).
Use
\[
 G(X)=\prod_{\nu=1}^{h+1}\Phi_l(\nu X),\qquad
 f(t)=\Delta G(1+q^2t)^{3D},
\]
where \(D\) is a positive even multiple of
\(\varphi(\Delta)\). We use \(q^2\) to distinguish the
positions of the two primes after finding their distance.

Write \(h_0\) for the absolute logarithmic height.
The height calculation in Theorem~\ref{th:fields89} gives
\begin{equation}\label{eq:height90}
 M(t)=h^{-1}\log N^+(f(t))\ge1+\log k+6h_0(t),
              \qquad h_0(f(t))\le C_1 M(t).
\end{equation}
Indeed use \(h_0(1+q^2t)\ge h_0(t)-\log(2q^2)\),
increasing the power of two in \(\Delta\) before choosing
\(D,c\). The positive part of the bound for the good
factor suffices, as \(D\ge1\). Here \(N^+\) is the norm
of the positive part of the finite divisor. The distance
has no positive order over any permitted prime. As in
that theorem \(f\) is injective on \(A_L\). At every
place above \(q\) its order is one, and
\begin{equation}\label{eq:q90}
                    f(t')/f(t)\equiv1\bmod q^2 .
\end{equation}

For a sufficiently large fixed integer \(b\) put
\begin{equation}\label{eq:forms90}
 \begin{aligned}
  W(t,Z)&=c+f(t)^b(1+qZ), & L_i(t,Z)&=W(t,Z)+i f(t),\\
  C_{ij}(t,Z,V)&=V L_i(t,Z)L_j(t,Z)-1, &
  C(t,Z,V)&=\prod_{(i,j)\in\mathcal I}C_{ij}(t,Z,V).
 \end{aligned}
\end{equation}
The letters \(L_i\) now denote the displayed affine
functions of \(Z\). At any fixed \(t\in A_L\), each
\(C_{ij}\) is a cubic in two witnesses, linear in \(V\),
and its zero set over \(L\) is the affine line with two
points removed. The product has degree \(16380\) in
the witnesses. We use the product to express a finite
union, making no irreducibility assertion for it.

\begin{lemma}\label{lem:list90}
Over the localisation of \(\mathcal O_L\) at a finite
permitted support \(T\), the entire list of solutions
\((i,j,t,Z,V)\) of the individual cubics is finite and
computable. We can choose \(b\) so that the initial list
for \(T=\varnothing\) is empty. If \(\#T\) stays bounded
and its primes are at most \(X^{O(1)}\), the heights of
\(t,x=L_i,y=L_j,z=y/x\) are bounded by \(X^{o(1)}\)
on all the lists.
\end{lemma}
\begin{proof}
Let \(r=j-i\). At any point, \(x,y\) are units and
\(x-c-i f(t)\ne0\) since \(q\) is not inverted.
Divisibility outside \(T\) gives
\[
    b M(t)\le h_0(x-c-i f(t)).
\]
Using \(x=r f(t)/(z-1)\), the right side is at most
\(h_0(z)+2C_1 M(t)+\log(12 k^2 c)\).
Thus \(h_0(z)>20 M(t)\) for all sufficiently large \(b\).
On the other hand the positive divisor of \(1-z\)
outside \(T\) gives the exact formula
\[
     h_0(1-z)=M(t)+\log r+
            \sum_{v\in T_L\cup V_\infty}\log^+|1-z|_v^{-1},
\]
where \(T_L\) consists of the places above \(T\).
Since \(\log r<M(t)\), the part before the sum is less
than \(h_0(z)/10\). The same fixed unit estimate as after
\eqref{eq:mass88} bounds \(h_0(z)\) effectively, independently
of further increases in \(b\). Now enumerate the bounded
lists of \(t,z\) and recover \(Z,V\) by the equations.
Increasing \(b\) excludes the empty-support list.
For the varying support estimate apply the proof of
Lemma~\ref{lem:ratio88}. Its only use of the first term
in the mass identity is the bound by \(h_0(z)/10\), so
the same determinant estimate applies with \(M(t)+\log r\).
This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:two90}
For every old finite support \(T\) and every prescribed
\(t\in\Z[T^{-1}]\), we can effectively add two arbitrarily
large permitted rational primes \(p<p'\) so that exactly
one new entry occurs in the list of Lemma~\ref{lem:list90}.
It occurs at \(t\), with \(Z\) a positive integer. If
\(f(t)=a/d\) is in lowest terms with \(d>0\), its last
witness is
\[
                         V=\frac{d^{2b}}{p p'} .
\]
\end{lemma}
\begin{proof}
Choose the prime \(c>h+1\) by Dirichlet's theorem. Exclude \(c\) from
all additions. Since \(c^h\not\equiv0,1\bmod l\), the
factors \(\Phi_l(\nu(1+q^2t))\) cannot vanish modulo
\(c\) at a rational input integral there. Thus \((a,c)=1\).

The denominator \(d\) is supported on \(T\), and its prime
exponents are multiples of \(3D\), so \(d\equiv1\bmod\Delta\).
The numerator \(a\) is positive and divisible by \(\Delta\).
Apply Lemma~\ref{lem:may90} to the integral forms
\begin{equation}\label{eq:primes90}
  P_i(Z)=d^b L_i(t,Z)
        =c d^b+a^b(1+qZ)+i a d^{b-1}.
\end{equation}
They are pairwise distinct and congruent to \(c\bmod\Delta\).
Every prime dividing the common slope divides \(a\) and
divides none of the constants, which reduce to \(c d^b\)
there. At each remaining prime the number of forbidden
classes is at most \(k\), less than the prime.
Thus the forms are admissible.

For each \(Z\in[X,2X]\) yielding two primes choose one pair
\(p=P_i(Z), p'=P_j(Z)\), \(i<j\). The intended point has
\[
          x_0=p/d^b,\qquad y_0=p'/d^b,\qquad
          z_0=1+r f(t)/x_0,\qquad r=j-i .
\]
It is new because the denominator of \(V\) uses both primes.
It remains to exclude all other new solutions. Fix the pair
of positions temporarily. All forms and the old input are
fixed while \(X\) tends to infinity.

Write \(x',y',z'=y'/x'\) for the units and ratio of any
proposed point at \(t'\), of type \(i',j'\), and put
\(r'=j'-i'\). Both rational primes remain prime in \(L\).
By Lemma~\ref{lem:list90} and the old unit lattice the
possibilities for \(x',z'\) are specialisations of
\(X^{o(1)}\) pairs of functions
\[
 \mathcal X=c_1 U^{a_1}(U+r f(t))^{b_1},\qquad
 \mathcal Z=c_2 U^{a_2}(U+r f(t))^{b_2},
              \qquad U=x_0 .
\]
The exponents are integers of absolute value \(X^{o(1)}\),
and the \(c_i\) here are old units of height \(X^{o(1)}\).
Indeed the two valuations bound the exponents, and dividing
out the corresponding powers of \(p,p'\) leaves units
of the fixed group, of that same height order. The factors
\(d^b\) have been absorbed in the coefficients.
We need
\[
              \mathcal X(\mathcal Z-1)/(r'\Delta)
                      \quad\text{to take a cube value in } L.
\]

If \(\mathcal Z\) is nonconstant, the one-variable
argument of Lemma~\ref{lem:sievecubic88} leaves, apart
from \(O(X^{4/5+o(1)})\) integers \(Z\), only fractional
linear maps permuting \(0,1,\infty\) on \(z_0\).
For clarity, the three endpoints for \(U\) are now
\(0,-r f(t),\infty\). Outside the permutation case
the fibre of one has a point off these endpoints,
of multiplicity one or two by the logarithmic derivative.
The same statement holds at the split sieve primes
of size \(X^{1/5}\), after discarding \(X^{o(1)}\) of
them for coefficient or endpoint reductions and the
fixed bad primes. At the remaining primes the affine
map from \(Z\) to \(U\) is invertible modulo the prime.
The factor \(\mathcal X\) has no zero or pole at the
indicated point. The cubic cover is geometrically integral
and has genus \(X^{o(1)}\), leaving fewer than half the
residues for large \(X\) by Hasse--Weil. The one-dimensional
interval version of the same second moment gives the
claimed loss, including the union over expressions.
There are only finitely many pairs of positions to consider.

If \(\mathcal Z\) is constant, the two exponents vanish.
Remove choices of \(Z\) for which one of \(p,p'\) lies
below a positive divisor of \(z'-1\ne0\).
There are \(X^{o(1)}\) such primes over all constant
expressions, each costing at most two choices for the
fixed pair of linear forms. Now the new places give zero
in the mass sum, so the old logarithmic estimate bounds
\(z'\) and \(t'\) independently of \(X\).
Only a fixed finite list of points is possible and their
denominators cannot use the new primes for large \(X\).

In the remaining case \(z',z_0\equiv1\bmod q\), so the
permutation gives \(z'=z_0\) or \(1/z_0\). The ratio
\[
     \frac{z'-1}{z_0-1}
       =\frac{r'}r\frac{f(t')}{f(t)}\frac{x_0}{x'}
       \equiv \frac{r'}r\bmod q
\]
uses \(x',x_0\equiv c\bmod q\). The reciprocal would give
\(-1\bmod q\), impossible since \(0<r+r'<q\).
Hence \(r'=r\), and
\(\lambda=x'/x_0=f(t')/f(t)\) is a unit. By
\eqref{eq:q90} it is one modulo \(q^2\).
Since \(b\ge2\), comparison of \(x'\) and \(\lambda x_0\)
modulo \(q^2\) gives \((i'-i)f(t)\equiv0\bmod q^2\).
The order of \(f(t)\) at \(q\) is one, so \(i'=i\)
and \(j'=j\).

The positive divisors of \(f(t')\) and \(f(t)\) agree
since neither distance has positive order over the support.
If \(\lambda\ne1\), subtract the equations for
\(x'-i f(t')\) and \(\lambda(x_0-i f(t))\) outside
the support. This gives
\[
 b M(t)\le h_0(c(\lambda-1))
          \le\log(2c)+2C_1 M(t),
\]
which is impossible for our choice of \(b\).
Injectivity of \(f\) now forces \(t'=t\), then both
witnesses agree. The losses are smaller than
\(X^{1-o(1)}\), proving existence. Enumeration with the
full finite list comparison proves effectiveness.
\end{proof}

\subsection{Exact counts and an integral choice of the pair}

\begin{theorem}\label{th:units90}
Fix \(L\) as above and a computable nondecreasing unbounded
function \(B_0\) on \(\mathbb N\). There is an infinite
recursive set \(S\) of primes inert in \(L\), with
\[
   \#(S\cap[1,X])\le B_0(\lfloor X\rfloor),\qquad
   \sum_{p\in S}p^{-\epsilon}<\infty\quad(\epsilon>0),
\]
for which the following assertions hold.
\begin{enumerate}
\item For each program on rational tuples of positive arity
one can compute an integer polynomial \(J\) such that
on every ring \(R\subseteq B\subseteq A_L\) the equation
\(C(J(\mathbf t),Z,V)=0\) has exactly as many solutions
in \(B^2\) as the program prints distinct outputs at
\(\mathbf t\in R^n\), and none at
\(\mathbf t\in B^n\setminus R^n\).
All solutions satisfy \(Z\in\Z_{>0}\), \(V\in\Q_{>0}\).
The reduced denominator of \(V\) is the product of two
distinct elements of \(S\). For \(\mathbf t\in\Z^n\)
one has \(V\in\mathcal D_S\).
\item One can replace the product by a single polynomial
in three witnesses \(Y,Z,V\), linear in \(V\).
At each parameter in \(A_L\) its zero set over \(L\)
is smooth, geometrically integral and rational.
The counts and restrictions remain valid, with \(Y\)
a positive integer at most \(5460\).
\item Every single quadratic equation over
\(\mathcal A[S^{-1}]\) is decidable, uniformly in the
order \(\mathcal A\) in any number field and the equation.
Already among the individual plane cubics in (i), the
decision problem is undecidable on ordinary integer inputs.
This remains so when the domains of the witnesses are
restricted to \(\Z_{>0}\times\mathcal D_S\).
\end{enumerate}
\end{theorem}

\begin{proof}
Use integer tags for the program and arity with the injective
pairing on \(A_L\) as in Theorem~\ref{th:fields89} for
ground field \(\Q\). Enumerate requests on tuples of the
current rational localisation. For each distinct output at
each tuple request one solution at its paired code.
Process by first arrival, dovetailing over programs,
arities, tuples and running times. Apply Lemma~\ref{lem:two90}
to each request and keep the complete list over the larger
localisation of \(L\). Every tuple in the final rational
ring eventually enters the enumeration, and every solution
already occurs at a finite stage. The comparison includes
the positions of the pair. No two entries describe the
same solution even after forgetting the pair, because
each new \(V\) has two fresh denominator primes.
Injectivity of pairing on the larger ring excludes inputs
outside \(R^n\). At integer inputs the paired code and
the distance are integral, so \(d=1\) in that lemma.

To ensure (iii), also visit every finite Galois extension
of \(\Q\) and each conjugacy class infinitely often.
If compatible with the class of \(c\bmod\Delta\) in
\(\Q(\zeta_\Delta)\), add a single prime of the combined
class without changing any list. We spell out why the
argument of Theorem~\ref{th:uniform89} still applies.
There are \(\gg X/\log X\) candidates in \([X,2X]\)
by Chebotarev. For any new point the units \(x',z'\)
are old units times powers of that one prime, with the
bounds of Lemma~\ref{lem:list90}. If the exponent in
\(z'\) is nonzero, the one-variable cube test of
Lemma~\ref{lem:two90} has a simple zero off zero and
infinity and costs \(O(X^{4/5+o(1)})\) candidates.
If the exponent vanishes, the constant case of that lemma
applies. The finitely many values of \(r'\) do not change
these bounds. Thus the search by list comparison terminates.
The primes of \(S\) in an unramified Frobenius class
are now absent or infinite according to compatibility,
so the decision argument of Theorem~\ref{th:uniform89}
applies to every localised order. At every addition impose
growth beyond the stage number, all old primes,
\(2^{j^2}\) and a point where \(B_0\) reaches \(j\),
for \(j\) the size after that addition. This gives
recursiveness and both sparsity bounds.

For (ii) number the pairs by \(1,\ldots,m\).
By interpolation choose integer polynomials \(I(Y),J_1(Y)\)
and \(D_0=m!\) so that at label \(s\) of \((i,j)\)
they have values \(D_0 i,D_0 j\). Increase the lower
cutoff on \(S\) beyond \(m\). Put
\[
    U(Y)=2^a D_0\prod_{s=1}^m(Y-s),\qquad
    B_1(Y)=G(U(Y)),
\]
where \(a\) here is an auxiliary exponent.
For \(Y\in A_L\) the polynomial \(B_1(Y)\) is a unit
exactly at the labels, for sufficiently large fixed \(a\).
Indeed the good-factor estimate from
Theorem~\ref{th:fields89} gives, for a unit value,
\[
       0\ge \log c_0+(l-1)h_0(U(Y)).
\]
No factor has positive order above \(S\), and outside \(S\)
each is integral. If \(U(Y)\ne0\) its height is at least
\(a\log2\), by divisibility over two. At a label
\(G(0)=1\). Moreover \(B_1(Y)\equiv1\bmod D_0\).
Use the equation
\begin{equation}\label{eq:graph90}
  V B_1(Y)
     \big(D_0 W+I(Y)f(t)\big)
     \big(D_0 W+J_1(Y)f(t)\big)=D_0^2 .
\end{equation}
Every point in the larger ring forces \(B_1(Y)\) to be
a unit by the congruence. At a label cancellation of
\(D_0^2\) gives exactly the corresponding cubic.
Over \(L\) the surface is the graph of a reciprocal on
a nonempty principal open subset of the plane. This
proves all geometric assertions. The argument in the
larger ring also proves the restrictions for all the
intermediate rings.

Finally take an integer input to a program printing
zero precisely on a nonrecursive computably enumerable
set of integers. The product equation is soluble exactly
there. Deciding the finite list of cubics would decide
that set. Every solution on such an input already lies
in the two restricted domains. The argument proves
undecidability for the family and for at least one
fixed pair, without identifying that pair or assigning
the entire predicate to one pair.
\end{proof}

\begin{example}\label{ex:pair90}
Here is a small calculation of the position test, outside
the large constants used in the construction.
Take \(q=7,\ f=7,\ c=1,\ b=2\), positions \(0,1,2\)
and \(Z=1\). Then \(W=393\) and the three values are
\(393,400,407\). The pairs \((0,1),(1,2)\) both have
difference seven. If a common scale is one modulo \(49\),
the first coordinates would have to agree modulo \(49\).
Their residues are \(1\) and \(8\), so the second pair
cannot replace the first. For an actual prime pair in
this small model take \(Z=33\). Then \(W=11369\).
The pair at positions \(0,2\) consists of the primes
\(11369,11383\), giving \(V=1/129413327\).
The script \path{verification90/units90.py} checks the
primes by trial division. The large-support
existence argument uses the sieve, not this calculation.
\end{example}

\section[One plane curve with two denominator primes]{Exact counts on one plane curve with two denominator primes}
\label{sec:single91}

The positions of the two primes in Lemma~\ref{lem:may90}
are not known in advance. In Section~\ref{sec:units90} they
gave a finite union of cubics or one surface with a third
witness. Here we use one smooth plane curve. Its two missing
points are fixed once the input is known. We encode the
positions by divisibility of a product and use a height
bound for the entire product. This allows different primes
in the modulus to select different factors.

Use \(k=105,\ \mathcal I,\ m=5460\) from
Definition~\ref{def:pair90}. As in Theorem~\ref{th:units90},
let \(L\) be the degree \(h\) subfield of \(\Q(\zeta_w)\)
for a prime \(w>3\) with \(h\mid w-1\), allowing \(L=\Q\).

\begin{theorem}\label{th:single91}
For every computable nondecreasing unbounded
\(B_0\colon\mathbb N\to\mathbb N\) there is an infinite
recursive set \(S\) of rational primes inert in \(L\) with
\[
 \#(S\cap[1,X])\le B_0(\lfloor X\rfloor),\qquad
 \sum_{p\in S}p^{-\epsilon}<\infty\quad(\epsilon>0).
\]
Put \(R=\Z[S^{-1}]\) and \(A_L=\mathcal O_L[S^{-1}]\).
There is one integer polynomial \(P(t,Z,V)\) of total degree
\(5462\) in the two witnesses, linear in \(V\), with the
following properties.
\begin{enumerate}
\item For each program enumerating distinct outputs on
ordinary integer tuples of positive arity \(n\) one can
compute an integer polynomial \(I\) such that on every
ring \(R\subseteq B\subseteq A_L\), for every
\(\mathbf t\in B^n\), the number of solutions in \(B^2\) of
\[
                         P(I(\mathbf t),Z,V)=0
\]
is the number of distinct outputs at \(\mathbf t\) if
\(\mathbf t\in\Z^n\), and zero otherwise.
Every solution has \(Z\in\Z_{>0}\) and \(V\in\Q_{>0}\).
The reduced denominator of \(V\) is a product of two
distinct primes in \(S\). The primes used for different
solutions at a fixed input are disjoint.
\item With another input polynomial the same counts hold
for a program on tuples from \(R\), with rejection outside
\(R^n\). Here both witnesses are positive rational numbers
and the preceding denominator assertions hold at ordinary
integer inputs.
\item At every \(t\in A_L\) the plane curve over \(L\) is
isomorphic to an affine line with two distinct rational
points removed. Every single quadratic equation over
every localised order \(\mathcal A[S^{-1}]\) in any number
field is decidable uniformly as in Theorem~\ref{th:uniform89}.
\end{enumerate}
\end{theorem}

In particular a single geometrically integral plane family
suffices for undecidability on integer inputs when the first
witness must be a positive ordinary integer and the second
has reduced denominator a product of two primes in \(S\).
The numerator of that second witness is allowed to vary.
The theorem retains an infinite set of permitted primes.

\subsection{An equation imposing the product congruence}

Put
\[
 A=\operatorname{lcm}(1,\ldots,k-1),\qquad
 r_{ij}=j-i,\qquad r_*=-\sum_{(i,j)\in\mathcal I}r_{ij}.
\]
Add an index \(*\) with first position zero and signed
difference \(r_*\). For any index \(\eta\) in this enlarged
list write \(i_\eta,r_\eta\) for its first position and
difference.

Use the choices of Section~\ref{sec:units90} with the
following specifications. Choose \(l>\max(k,h+1)\) and
\(G(X)=\prod_{\nu=1}^{h+1}\Phi_l(\nu X)\) as there.
Take \(q>2(|r_*|+k)\) avoiding \(lwG(1)G'(1)\).
Form \(\Delta\) and its prescribed unit class as there,
taking the power of two large enough for the pairing and
\(q\) to exponent one. Choose the prime representative
\(c>k+h+1\), so in particular \(c\) is primitive modulo
\(l\) and \(w\). Put \(D_0=\Delta/q\). Choose an auxiliary
prime \(a>k\) prime to \(c\Delta G(1)\). Define
\begin{equation}\label{eq:small91}
 \beta=Aca q^2,\qquad
 F(t)=qG(1+\beta t)^{3D},\qquad
 f(t)=D_0 F(t),\qquad g(t)=A f(t),
\end{equation}
where \(D\) is a positive even multiple of
\(\varphi(\Delta)\). All inverted primes will be sufficiently
large, outside the prime divisors of \(\beta\Delta\), and
congruent to \(c\bmod\Delta\).

In \(\Z[t]\), \(F\) is comaximal with the integer \(Aca\).
Indeed at each prime dividing that integer the reduction of
\(F\) is the nonzero constant \(qG(1)^{3D}\). For a prime
dividing \(A\) this uses \(p<l\), so that \(\Phi_l\) has
no root in \(\F_p\). At \(c\) it uses that \(c\) is primitive
modulo \(l\). At every inverted prime the residue field
has order \(p^h\not\equiv0,1\bmod l\), so neither \(F\)
nor \(f\) has positive order there on the localised ring.
At \(q\) they have order one and
\[
                     f(t')/f(t)\equiv1\bmod q^2
\]
for all arguments of the ring. Also \(f\) is injective
there, by the divided difference argument using \(G'(1)\)
in Section~\ref{sec:fields89}. In detail, equality of the
values gives a root of unity congruent to one at \(q\)
as the quotient of the two \(G\)-values. It is one since
\(q\) is odd and unramified, and the divided difference
is a unit there.

Suppress \(t\) in the following polynomials. Define
\begin{equation}\label{eq:product91}
 \begin{aligned}
 H(Z)&=\prod_{\eta}
       \big(a r_\eta Z-A(ac+(a i_\eta+1)f)\big),\\
 H_0&=H(0),\qquad H_1=H(-g),\\
 E(Z)&=H_1+\frac{H_1-H_0}{g}Z .
 \end{aligned}
\end{equation}
The extra index ensures that the coefficient of \(Z\)
in \(H\) vanishes modulo \(F\), since \(\sum_\eta r_\eta=0\).
Consequently the displayed quotient is an integer polynomial
in \(t\) divisible by \(F\). Both \(H_0,H_1\) reduce to
\((-Aac)^{m+1}\) modulo \(F\), so are invertible there.
Also \(E\equiv H_1\bmod F\) identically in \(Z\).
No factor of \(H\) can vanish at integral arguments of the
localised ring, since each reduces to \(-Af\) modulo \(a\).

For an integer \(b\ge1\) choose \(J\in\Z[t]\) with
\(J H_0H_1\equiv1\bmod F^b\), lifting the inverse by a
finite geometric sum. The polynomial
\[
     W(Z)=A^2 J\,\frac{H(Z)E(Z)-H_0H_1}{Z(Z+g)}
\]
has integer coefficients, since its numerator vanishes at
both \(0\) and \(-g\) and the division is monic.
It has degree at most \(m\) in \(Z\). Put
\[
 \begin{aligned}
 P(t,Z,V)&=F^b Z(Z+g)V-U(t,Z),\\
 U(t,Z)&=A^2+Z(Z+g)\big(W(Z)+F^b K(t)(1+Z^m)\big).
 \end{aligned}
\]
The polynomial \(P\) is absolutely irreducible even with
the parameter left free. Indeed \(U(t,0)=U(t,-g)=A^2\)
excludes every nonconstant factor of its coefficient of
\(V\) from its constant term. Apply Gauss's lemma.

Choose the positive correction \(K(t)\) as follows. Write
\(W=\sum_{i=0}^m w_i(t)Z^i\), including zero coefficients.
For real \(x\) one has \(\Phi_l(x)\ge1/2\), using
\((1+|x|^l)/(1+|x|)\) at negative \(x\).
Thus for real \(t\) we have \(F(t)^{-b}\le
2^{3Db(h+1)}\). Take
\[
        K(t)=2^{3Db(h+1)}\sum_{i=0}^m(1+w_i(t)^2).
\]
This makes \(K(t)(1+Z^m)+W(Z)/F^b>0\) for \(Z>0\)
and gives degree exactly \(m+2\) in the witnesses.
At the two punctures the value of \(U\) is \(A^2\).
Thus every stated fibre is the graph of a regular
function on the punctured line.

For a finite permitted support \(T\) work in
\(\mathcal O_L[T^{-1}]\). At fixed \(t,Z\) the equation
has a solution in \(V\) exactly when
\begin{equation}\label{eq:two91}
                 Z(Z+g)\mid A^2,\qquad F^b\mid H(Z).
\end{equation}
Indeed \(U\equiv A^2 J H E\bmod F^b\) with the three
multipliers of \(H\) units modulo \(F^b\). The first
condition follows by reducing the equation modulo
\(Z(Z+g)\). Conversely that condition makes \(Z(Z+g)\)
coprime to \(F\), so both divisibilities together give
\(F^b Z(Z+g)\mid U\). This proves the equivalence, with
a unique \(V\). The equivalence persists for the full
localisation, since any finite tuple uses only finitely
many primes.

\subsection{Height bounds without selecting a common factor}

Use the absolute logarithmic height \(h_0\) as in
Section~\ref{sec:units90}. Put
\[
      M(t)=h^{-1}\log N^+(F(t)),\qquad
      M_1(t)=M(t)+\log(A D_0).
\]
Since \(t\) is integral over \(q\), \(M(t)\ge\log q>1\).
The good-factor estimate of Section~\ref{sec:fields89}
now reads
\[
 M(t)\ge \log q+
   3D\max\{0,\log c_0+(l-1)h_0(1+\beta t)\}
\]
with an effective \(0<c_0\le1\).
All primes dividing \(\beta\) were excluded from inversion.
Using \(h_0(t)\le h_0(1+\beta t)+\log(2\beta)\) gives
an effective constant \(C_1\), independent of \(b,T\), with
\[
   h_0(t)+h_0(F(t))+h_0(f(t))+h_0(g(t))+M_1(t)\le C_1 M(t).
\]
Here no increase in the power of two after choosing \(c\)
is needed.

At a point of \eqref{eq:two91} write \(z=(Z+g)/Z\).
Both factors \(Z,Z+g\) are nonzero and have all their
finite divisors over \(T\) and the fixed prime divisors
of \(A\). In particular \(z\ne1\) is a unit on that
enlarged set. As \(Z=g/(z-1)\), we have
\[
 bM(t)\le h_0(H(Z))
       \le (m+1) h_0(z)+C_2 M(t)
\]
for an effective fixed \(C_2\). The first inequality uses
\(H(Z)\ne0\) and divisibility by \(F^b\) off \(T\).
The second follows by applying the sum and product height
inequalities to the \(m+1\) displayed linear factors.
Thus by taking \(b\) large we ensure \(h_0(z)>20 M_1(t)\).
On the other hand
\begin{equation}\label{eq:mass91}
 h_0(1-z)\le M_1(t)+
      \sum_{v\mid T A\ \mathrm{or}\ v\mid\infty}
                          \log^+|1-z|_v^{-1},
\end{equation}
where \(v\mid T A\) means that \(v\) lies over a prime of
\(T\) or a prime dividing \(A\). Indeed at each remaining
finite place \(Z\) is a unit and \(1-z=-g/Z\).
The normalised weights in the sum are those of
\eqref{eq:mass88}.

It follows exactly as in Lemma~\ref{lem:list90} that the
lists of all \(t,Z,V\) for finite \(T\) are effective and
finite. For clarity, the fixed unit estimate bounds the sum
in \eqref{eq:mass91} by \(O_{T,A}(\log(2+h_0(z)))\)
effectively. This bounds \(h_0(z)\), then \(M(t),h_0(t)\),
independently of further increases in \(b\). One recovers
\(Z,V\) from \(t,z\). At \(T=\varnothing\) increase \(b\)
to exclude all solutions by the first height inequality.
For a bounded number of primes of size \(X^{O(1)}\),
Lemma~\ref{lem:ratio88} gives
\(h_0(z),h_0(Z),h_0(t)\le X^{o(1)}\).
Its determinant argument only requires that the sum over
the enlarged set of places account for a fixed positive
fraction of \(h_0(z)\) when large, as ensured by
\eqref{eq:mass91}. We will increase \(b\) once more by
an effective bound independent of \(t,T\).

\subsection{Producing and isolating the prime pair}

Fix a rational input \(t\in\Z[T^{-1}]\) and write
\(f(t)=u/d\) in lowest terms, \(d>0\). Both \(u,d\)
are positive, and \(d\) is supported on \(T\) with all
orders divisible by \(3D\). Hence \(d\equiv1\bmod\Delta\),
\(\Delta\mid u\) and \(\gcd(u,ac)=1\).
Choose an ordinary integer \(v\) with \(av\equiv1\bmod u^b\).
Consider the \(k\) forms in the ordinary integer \(n\)
\begin{equation}\label{eq:prime91}
                   p_i(n)=cd+(v+i)u+u^b n,\qquad 0\le i<k .
\end{equation}
They are distinct and congruent to \(c\bmod\Delta\).
At every prime dividing \(u\) the common residue \(cd\)
is nonzero. All other primes exceed \(k\), so the system
is admissible. Lemma~\ref{lem:may90} gives
\(X^{1-o(1)}\) choices of \(n\in[X,2X]\) with a prime pair.
For any such pair \(p=p_i(n)<p'=p_j(n)\) put \(r=j-i\).
On adjoining the two primes to obtain \(T'\), take
\begin{equation}\label{eq:intended91}
           Z_0=\frac{A p}{r d},\qquad
           Z_0+g=\frac{A p'}{r d},\qquad z_0=p'/p .
\end{equation}
The first condition in \eqref{eq:two91} follows by division.
For the second, the factor of \(H\) at \((i,j)\) equals
\[
        \frac{A u}{d}\big(av-1+a u^{b-1}n\big),
\]
divisible by \(F(t)^b\) in the new localisation. In fact
the divisibility already holds over \(\Z[T^{-1}]\).
The unique second witness is rational and positive.
At both fresh primes \(V\) has order \(-1\), since the
numerator is \(A^2\) modulo those primes, \(F(t)\) is
a unit there for large \(X\), and exactly one of \(Z_0,Z_0+g\)
has order one. At an ordinary integer input \(d=1\), so
\(Z_0\) is a positive integer and
\begin{equation}\label{eq:den91}
 F(t)^b V=\frac{r^2}{pp'}+ W(Z_0)
                       +F(t)^b K(t)(1+Z_0^m).
\end{equation}
Outside the two new primes \(Z_0(Z_0+g)\) divides \(A^2\)
and the product congruence holds even over the ordinary
integers. The coprimality in \eqref{eq:two91} therefore
gives integrality of \(V\) at every other prime, including
the old primes. This proves the exact reduced denominator
assertion without requiring the numerator to be one.

Fix the pair of positions while excluding unwanted solutions.
For any new point at \(t'\) write \(Z'\) and \(z'\) for
the corresponding first witness and ratio. As in
Lemma~\ref{lem:two90}, inertness of the two new primes and
the height bounds leave \(X^{o(1)}\) possible pairs of
expressions
\[
   \mathcal X=b_1 P^{a_1}(P+r u)^{d_1},\qquad
   \mathcal Z=b_2 P^{a_2}(P+r u)^{d_2}
\]
for \(Z'\) and \(z'\), evaluated at \(P=p_i(n)\).
Their scalar factors are units over \(T\) and the prime
divisors of \(A\) in \(L\), and their heights and all
absolute exponents are \(X^{o(1)}\). Here \(P\) temporarily
denotes an independent variable. The necessary cube test is
\[
                 \mathcal X(\mathcal Z-1)/(A\Delta)
                                \in L^3
\]
at the specialisation, by \eqref{eq:small91}. The
one-variable sieve of Lemma~\ref{lem:two90} applies with
endpoints \(0,-r u,\infty\) and a fixed nonzero affine
slope \(u^b\). Except on \(O(X^{4/5+o(1)})\) values of
\(n\), every nonconstant quotient passing the test is a
permutation of \(0,1,\infty\) applied to \(z_0\).
For a constant quotient, both exponents vanish. Exclude
primes under positive divisors of each nonzero \(z'-1\)
on that list, at cost \(X^{o(1)}\) values of \(n\).
The remaining old unit list is bounded using
\eqref{eq:mass91} since the new places add nothing to
the sum. Thus \(z'\) and \(t'\) range over fixed finite
lists by the height estimates. The formula
\(Z'=g(t')/(z'-1)\) and the equation for \(V'\) then
give a fixed finite list of points, all old for sufficiently large \(X\).

We treat the permutations in two steps. First work at
one place above \(q\). Both \(Z'\) and \(Z_0\) are units
there, so \(z'\) and \(z_0\) are one modulo \(q\).
Only \(z_0\) and its reciprocal remain.
The product congruence at \(t'\) gives at least one index
\(\eta\) with \(r_\eta Z'\equiv Ac\bmod q\) there.
Consequently
\[
      \frac{z'-1}{z_0-1}
        =\frac{f(t')}{f(t)}\frac{Z_0}{Z'}
                         \equiv\frac{r_\eta}{r}\bmod q .
\]
The reciprocal gives \(-1\bmod q\), impossible since
\(r_*\) is strictly less than \(-k\) and \(q>2(|r_*|+k)\).
Hence \(z'=z_0\), and
\[
                \lambda=Z'/Z_0=F(t')/F(t).
\]
Outside \(T'\) and the prime divisors of \(A\) the first
ratio is a unit. At the prime divisors of \(A\) the second
ratio is a unit, by construction. Thus \(\lambda\) is a
\(T'\)-unit. Neither \(F\)-value has positive orders above
\(T'\), so their positive divisors agree. In particular
\(M(t')=M(t)\) and \(h_0(\lambda)\le 2C_1 M(t)\)
by our initial choice of \(C_1\).

Second, substitute \(Z'=\lambda Z_0,\ f(t')=\lambda f(t)\)
in the \emph{whole} product \(H\) at the new argument.
Multiply that product by \(r^{m+1}\) and use
\[
     arZ_0\equiv A(ac+(ai+1)f(t))\pmod{F(t)^b}.
\]
At all places of positive order on \(F(t)\) we obtain
divisibility by \(F(t)^b\) of the single number
\begin{equation}\label{eq:allfactors91}
 \prod_\eta A\big(
    ac(r_\eta\lambda-r)
     +\lambda f(t)\big(r_\eta(ai+1)-r(a i_\eta+1)\big)
                         \big).
\end{equation}
Indeed these places are outside \(T'\) and see \(\lambda\)
as a unit. This deduction requires no agreement of the
local choices of factors. The height of \eqref{eq:allfactors91}
is at most \(C_3 M(t)\) for an effective constant independent
of \(b\), by the bounds on \(h_0(\lambda),h_0(f(t))\).
Choose \(b>C_3\) in addition to all preceding lower bounds.
If the product is nonzero its height is at least \(bM(t)\).
Hence one factor vanishes in \(L\).

Reduce this vanishing factor at \(q\).
Since \(\lambda\equiv1\bmod q\) it gives \(r_\eta=r\)
by the chosen size of \(q\), excluding the extra index.
After cancellation the equality is
\[
                   c(\lambda-1)+\lambda f(t)(i-i_\eta)=0 .
\]
At \(c\) both \(F\)-values and \(D_0\) are units. Reduction
there gives \(i=i_\eta\), since \(c>k\).
Thus \(\lambda=1\). Injectivity of \(f\) now gives
\(t'=t\), and \(Z'=Z_0\) determines the same \(V\).
This proves uniqueness outside the stated negligible sets.
There are only \(m\) pairs of positions, so their combined
loss is smaller than the Maynard lower bound. Searching by
exact comparison of the finite lists therefore terminates
and adds precisely one solution at the prescribed input.

\subsection{The two input domains}

\begin{proof}[Completion of the proof of Theorem~\ref{th:single91}]
Use two separate tags in the integer pairing polynomial
of Theorem~\ref{th:cyclopair87}, including also the program
and arity. Dovetail the first tag over ordinary integer tuples
and the second over tuples of the current rational localisation.
Add one block for each distinct output. All first-tag codes
are ordinary integers. Injectivity of the pairing on \(A_L\)
recovers both the tag and the original tuple, so there can be
no contribution to the first tag at a noninteger tuple, even
if its code belongs to the larger ring. The second tag likewise
rejects tuples outside \(R\). Every tuple of the eventual
rational localisation appears at a finite stage, and every
solution in \(A_L\) also occurs at a finite stage. The proof
above ensures that the witnesses are rational on every
entry. They therefore belong to \(R\), and intermediate rings
give exactly the same counts.

Use also the auxiliary primes of Theorem~\ref{th:units90},
excluding the finitely many additional fixed primes here.
For a single auxiliary prime, the variable quotient in the
preceding sieve is a scalar times one power of that prime.
A nonzero exponent gives a simple zero of the quotient minus
one off the endpoints, with the same one-dimensional loss
\(O(X^{4/5+o(1)})\). Constants are treated by
\eqref{eq:mass91} as above. Hence a compatible Frobenius
class supplies arbitrarily large auxiliary primes preserving
the list, by comparison with its positive Chebotarev density.
The same visits, cutoffs and finite list comparisons as in
Theorem~\ref{th:units90} give the asserted uniform decision
of quadratic equations, recursiveness and sparsity.
\end{proof}

\begin{example}\label{ex:single91}
Here is a scalar example of the polynomial and congruence
calculations, omitting the growth and pairing requirements.
Take \(k=4,\ A=D_0=6,\ a=7,\ c=5,\ b=2,\ F=29\).
Then \(f=174\), \(r_*=-10\), and the equation has degree
eight in the witnesses. With \(d=1,\ v=25951,\ n=8\),
the positions \(1,3\) give primes \(4757861,4758209\).
They yield \(Z_0=14273583\) and reduced denominator
\(22638897030949\) for \(V\).
The fractional part of \(F^2 V\) is
\(4/22638897030949\), independently of the integral
correction used for positivity.

Keeping the same constants but using \(F=29\cdot31\)
gives a useful check of the quantifiers. At \(Z=629997\)
the factor for \((0,1)\) vanishes modulo \(29^2\) and
the one for \((0,2)\) vanishes modulo \(31^2\).
No factor vanishes modulo \(F^2\), although the product
does. This example concerns the product congruence alone.
The script \path{verification91/single91.py} verifies these
calculations, compares divisibility of \(U\) and \(H\)
in every class modulo \(29^2\) for the first example, and
checks the signed differences for all \(5460\) positions.
\end{example}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}